\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[OT1]{fontenc}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage[margin=30mm,top=27mm,bottom=26mm,headheight=16pt]{geometry}
\usepackage{color}
\usepackage[hyphens]{url}
\definecolor{ink}{rgb}{0.08,0.24,0.39}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false]{hyperref}

\let\S\secmark
\hypersetup{pdftitle={Minimal p-adic interpolation for modular forms and de Rham character families},pdfauthor={Fan Yangyu, Wan Xin}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newtheorem*{mainD}{Theorem D}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\Zp}{\mathbf Z_p}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cR}{\mathcal R}
\newcommand{\cW}{\mathcal W}
\newcommand{\cA}{\mathscr A}
\newcommand{\dR}{\mathrm{dR}}

\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\Fmin}{F_{\min}}
\newcommand{\Log}{\ell}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\loc}{\operatorname{loc}}

\newcommand{\rig}{\mathrm{rig}}
\newcommand{\Nrd}{\operatorname{N}_{\mathrm{rig}}}
\newcommand{\DdR}{D_{\dR}}
\newcommand{\gSum}{\tau}

\newcommand{\wt}{\langle x\rangle}
\title[Minimal $p$-adic interpolation for modular forms]{Minimal $p$-adic interpolation for modular forms and de Rham character families}
\author{Fan Yangyu}
\author{Wan Xin}
\date{}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.5ex plus .5ex minus .2ex}{.65ex plus .2ex}%
  {\normalfont\bfseries\raggedright}}
\makeatother
\hypersetup{bookmarksdepth=2}
\begin{document}

\begin{abstract}
For modular forms of even weight at odd primes we characterize a
global $p$-adic interpolation of the $p$-depleted critical values by
a growth bound, a central Taylor condition and a finite Fourier
test for first derivatives. The central condition is determined by
Kato's localized zeta element and a Hodge section; the resulting
function is the value of an admissible local functional in the
completed Iwasawa module. We construct it as a limit of polynomials
interpolating all critical weights. The construction allows every
local type at $p$ and supplies the scalar interpolation used in the
companion $p$-adic Birch--Swinnerton-Dyer formula. In the
supercuspidal elliptic case we prove that, for a fixed input and
scalar projection of the de Rham regulator, no nonzero global
analytic function realizes the germs at all primitive labels of one
sufficiently large conductor. A concrete
rank-at-least-two elliptic curve shows that Fan's original global
Fourier interpolation need not satisfy the central order condition.
\end{abstract}
\maketitle

\section{Introduction}

Let $f$ be a normalized cuspidal newform of even weight
$\kappa=2c\ge2$, of arbitrary nebentype. Fix an odd prime $p$
and suppose that the residual Galois representation is absolutely
irreducible over $G_{\Q}$. Let $K/\Qp$ be a finite coefficient
field, enlarged as necessary. We allow every local type at $p$.
At a supercuspidal prime there is no Frobenius refinement with
which to normalize a bounded or small-slope distribution.
In general the $p$-depleted critical values determine an analytic
function of growth order $\kappa-1$ only up to a logarithmic
correction. In this paper we specify the correction by a local
condition at the centre and a Fourier condition at finite characters.

\subsection{Characterization of the interpolation}

Write
\[
 \Zp^\times=\Delta\times\Gamma,\qquad
 \Delta=\mu_{p-1},\quad \Gamma=1+p\Zp,\quad \gamma=\exp(p).
\]
Let $\omega$ be the projection onto $\Delta$ and
$\langle u\rangle=u/\omega(u)$. Use $|p|_p=p^{-1}$ and fix
complex and $p$-adic embeddings of $\overline{\Q}$.
Put $a=c-1$ and $d=\kappa-2$. On the component of $x^a$ in
weight space use
\[
 X=\gamma^{-a}\theta(\gamma)-1,\qquad Y=1+X,\qquad
 \Log(X)=\log_p(1+X).
\]
The interpolation points are $X_{j,\chi}=\gamma^{j-c}
\chi^{-1}(\gamma)-1$, where $1\le j<\kappa$ and
$\chi|_\Delta=\omega^{j-c}$. Denote by $A_{j,\chi}$ the
normalized $p$-depleted critical values in \eqref{eq:hw-nodes},
using the common period \eqref{eq:hw-per}. The central point is
$X=0$. These normalizations are the same as in the companion
paper \cite{FW}.

Here is the finite Fourier test. For $0\le i\le d$ put
\begin{equation}\label{eq:weights}
 \beta_i=\gamma^{i-a},\qquad t_i=\beta_i^{-1},\quad Y_i=t_iY,
 \qquad w=a+\frac{\Log(X)}p,\qquad
 \lambda_i(w)=\prod_{\substack{0\le j\le d\\j\ne i}}
                                  \frac{w-j}{i-j}.
\end{equation}
Write $A_i(\zeta)=A_{i+1,\chi}$, where
$\chi|_\Delta=\omega^{i-a}$ and $\chi^{-1}(\gamma)=\zeta$.
For $M=p^N$ let
\begin{equation}\label{eq:singlepoly}
 P_{i,N}(Z)=\sum_{b=0}^{M-1}c_{i,N}(b)Z^b,\qquad
 c_{i,N}(b)=\frac1M\sum_{\zeta^M=1}\zeta^{-b}A_i(\zeta).
\end{equation}
Thus $P_{i,N}$ interpolates the values on $\mu_M$. Set
$H_N(Z)=M\log Z/(Z^M-1)$ with its removable singularities filled in.
For a function $u$ on $\mu_M$ write
$\mathcal D_{N,b}(u)=M^{-1}\sum_{\zeta^M=1}\zeta^{-b}u(\zeta)$.
For an analytic function $G$ define
\begin{equation}\label{eq:gentest}
 \begin{aligned}
 \mathcal R_N(b;G)
 &=\mathcal D_{N,b}\big(\zeta\mapsto\zeta G'(\zeta-1)\big)
                  -(b-M/2)c_{a,N}(b)\\
 &\quad-\frac1p\sum_{i\ne a}\lambda_i'(a)H_N(t_i)t_i^bc_{i,N}(b),
                           \qquad 0\le b<M .
 \end{aligned}
\end{equation}
The subtracted terms involve only the critical data at level $N$.
In weight two the sum over $i\ne a$ is empty.

We fix a section $\mathfrak s$ of the Hodge quotient of the
central representation $V$. Let $z_p$ be the localized Kato class
with the auxiliary Euler factors restored, in the free
$K[[X]]$-module $\cH$ of \eqref{eq:module}. Write
$z_p=X^m\widetilde z_p$ with $\widetilde z_p$ primitive. Its
dual exponential at $X=0$, or if that vanishes its first variation
for $\mathfrak s$, defines $h\in\{m,m+1\}$ and $C(X)$ in
\eqref{eq:hw-jet-data}. In particular $C(0)=A_{c,1}$.
The definition does not involve a Selmer rank or any conjectural
leading term.

\begin{mainA}[Characterization and construction]
There is a unique analytic function $G$ on this weight component,
over a finite extension of $K$, satisfying
\begin{enumerate}
 \item $G(X_{j,\chi})=A_{j,\chi}$ for every critical point;
 \item $\|G\|_\rho=O((1-\rho)^{1-\kappa})$ as $\rho\to1^-$;
 \item $G\equiv C\pmod{X^{h+1}}$;
 \item $\displaystyle\lim_{N\to\infty}
       \max_{h\le b<p^N}|\mathcal R_N(b;G)|_p=0$.
\end{enumerate}
It is nonzero. Put
$L^{\min}_{p,\mathfrak s}(f,s)=G(\exp(p(s-c))-1)$.
Its central Taylor expansion, divided by $a!$, is the value on $z_p$
of a $K[[X]]$-linear functional admissible for $\mathfrak s$.
For $p^N>h$ the maximum in (4) is $O(p^{-N})$.
\end{mainA}

The argument proves more. Let $F$ denote Fan's global critical
interpolation \cite[(11.6)]{Fan}, in our coordinate and period, and put
\begin{equation}\label{eq:divisor}
 D_c(X)=\Log(X)
 \prod_{\substack{1\le j<\kappa\\j\ne c}}
           \frac{\Log(X)-(j-c)p}{(c-j)p}.
\end{equation}
All interpolants satisfying (1)--(2) are precisely
$F+D_c\mathcal O_K[[X]][1/p]$ over $K$. Conditions (3)--(4)
choose the function
\[
 Q_{\min}=\left[\frac{C-F}{D_c}\right]_{<h},\qquad F_{\min}=F+D_c Q_{\min}.
\]
Here $[\ ]_{<h}$ is truncation through degree $h-1$. In particular,
minimality means a polynomial correction of degree less than $h$
in the fixed coordinate, not an assertion of smaller growth order.
It follows from the characterization rather than being an additional
arithmetic conjecture.

The choice of $\mathfrak s$ is independent of the interpolation
values. It affects the first variation when the divided local class
has zero dual exponential; otherwise $F_{\min}$ is independent of
the section. At supercuspidal primes the inertia-polar section
\cite[Theorem~1.1(a)]{Height} supplies a canonical choice.
In weight two its nondegeneracy theorem is used in \cite{FW}
to obtain the $p$-adic BSD formula with exact order equal to
the Selmer rank. The center condition, not the Fourier selection
among functions with that condition, controls this leading term.
Our construction here is independent of that application.
In the presence of a refinement, the $p$-depleted values in (1) must be
distinguished from the refined values used in classical interpolation.

\subsection{Comparison with earlier constructions}

The Fourier interpolation $F$ satisfies (1)--(2) and (4).
It coincides with $F_{\min}$ exactly when it also satisfies (3).
It need not do so: for the elliptic curve of conductor $1325$
and $p=5$, Theorem D proves that $F$ has a simple zero at the centre,
although the Mordell--Weil rank is at least two. The failure
of (3) in this example follows from the order formula in \cite{FW}.
The calculation of the simple zero is independent of the main
conjecture.

There is a separate issue concerning character families. Fan's local
analytic character vectors, after the indicated fixed de Rham
projection, agree on sufficiently ramified character disks with
the charts of Rodrigues Jacinto's regulator. They have the same
critical values as $F_{\min}$ but need not give its analytic germs.
Theorem B proves, in the supercuspidal elliptic case, that at
each sufficiently large conductor no nonzero analytic function
on the full weight component realizes all the projected germs
of that conductor for a fixed regulator input and projection.
Theorem C proves that any finite collection of finite Taylor
conditions at such characters can nevertheless be imposed while
preserving (1)--(3). The correction norms tend to infinity if
one prescribes arbitrarily many derivatives at a complete layer.

\subsection{Outline}

Section~\ref{sec:construct} specifies the local class and its
normalized first variation, proves the existence of an admissible
row for the selected interpolation, and identifies the permitted
corrections. Sections~\ref{sec:curves} and~\ref{sec:polynomials}
derive finite interpolation polynomials from the signed modular
symbols and show their convergence. Section~\ref{sec:criterion}
proves the uniform finite Fourier test in Theorem A. The remaining
sections compare the character families and the original global
interpolation, and give the counterexample in Theorem D.
\tableofcontents

\section{Kato's local class and minimal interpolation}\label{sec:construct}

\subsection{The central representation}

Let $K/\Qp$ be a finite coefficient field with integers $\mathcal O$,
enlarged as necessary. Let $f^*$ be the conjugate newform.
Write $V_1(f)$ for the cohomological representation of
\cite[Appendix~A]{Na}. We use its dual $V_{f,\rm ar}=V_1(f)^\vee$
as the arithmetic representation. Choose a stable lattice
$T_{f,\rm ar}\subset V_{f,\rm ar}$ and put
\[
 \begin{aligned}
 T&=T_{f,\rm ar}(1-c), & V&=T[1/p]=V_1(f^*)(c),\\
 T^\dagger&=\operatorname{Hom}_{\mathcal O}(T,\mathcal O(1)),
     & V^\dagger&=T^\dagger[1/p]=V_1(f)(c).
 \end{aligned}
\]
These identifications use \cite[(14.10.1)]{Kato}. Write
$\chi_{\cyc}=\omega(\chi_{\cyc})\Psi$ for the arithmetic
cyclotomic character. Use $\Lambda=\mathcal O[[\Gamma]]$
with $X=[\gamma]-1$ and put $R=K[[X]]$, the completion of
$\Lambda_{(X)}$. The inverse tautological action has expansion
\begin{equation}\label{eq:direction}
 [\Psi(g)]^{-1}\equiv1+X\xi(g)\pmod{X^2},\qquad
                     \xi=-\log\chi_{\cyc}/p .
\end{equation}
For $q\ne p$ put $P_{f,q}(Z)=\det(1-Z\operatorname{Fr}_{q,\rm geom}
\mid V_1(f)^{I_q})$. At $p$ use crystalline Frobenius on
$D_{\rm cris}(V_1(f))$. By \cite[(14.10.3)--(14.10.5)]{Kato}
these are the local Euler polynomials, and the reciprocal
roots for $f$ and $f^*$ have absolute value $q^{c-1/2}$
or $q^{c-1}$ at every finite $q$. In particular
\begin{equation}\label{eq:hw-S}
 P_{f,q}(q^{-c})\ne0,\qquad
 D_{\rm cris}(V)^{\varphi=1}=
 D_{\rm cris}(V^\dagger)^{\varphi=1}=0 .
\end{equation}
Thus for $V$ and $V^\dagger$ the rational local $H^0$ and
$H^2$ vanish everywhere at finite places. At $p$ the local
Euler characteristic and derived base change
\cite[(14.9.6)]{Kato} give
\begin{equation}\label{eq:module}
 \cH=H^1(\Qp,T\otimes_{\mathcal O}\Lambda(\Psi^{-1}))
        \otimes_\Lambda R,\qquad
 \cH/X\cH=H^1(\Qp,V).
\end{equation}
Indeed, by \eqref{eq:hw-S} the minimal free model over $R$
has only one term, in degree one, of rank two.

\subsection{Betti input and the local class}

Set $\sigma=(-1)^a$ and choose an algebraic primitive generator
$e^\sigma$ of the sign line in the Betti lattice of $f^*$
transported from $T(-c)$. This is possible by
\cite[pp.~161--162]{Kato} and scaling to the prescribed
valuation. Let $z^{(p)}$ be its image under Kato's cyclotomic
map \cite[Theorem~12.5(1)]{Kato}, or equivalently
$\mathbf z_1^{\rm Ka}(f^*)$ in \cite[Theorem~A.1]{Na}.
Here we transport both input and class by the Tate twist $c$
and take the trivial tame branch. The untwisted sign is
$(-1)^{\kappa-c-1}=\sigma$, and only the factor at $p$ is omitted.

For a finite set $S$ containing $p,\infty$ and all level
primes, let $S_f$ consist of its finite places. Write
\begin{equation}\label{eq:v}
 \begin{gathered}
 E_S(X)=\prod_{q\in S_f\setminus\{p\}}
       P_{f,q}\big(q^{-c}[\langle q\rangle]^{-1}\big),
 \qquad z^S=E_S(X)z^{(p)},\\
 z_p=\loc_p z^{(p)}=E_S(X)^{-1}\loc_p z^S\in\cH .
 \end{gathered}
\end{equation}
The last equality holds in $R$ by \eqref{eq:hw-S}.
It removes all auxiliary deletions independently of $S$.
We do not require $E_S(0)$ to be an integral unit.

We will divide $z_p$ by its full power of $X$, so we first
show that it survives completion. Take $\chi|_\Delta=\omega^{-a}$
of arbitrarily high conductor with $L(f,\chi,1)\ne0$.
For $\kappa=2$ use \cite[Theorem~13.5(2)]{Kato}. For $\kappa\ge4$ use
part~(1) there for $f^*$ twisted by $\chi^{-1}$ at $\kappa-1$
and the functional equation. At high conductor the local
factor is one since the twist is nontrivial on the kernel
of the inertial action in the Weil--Deligne representation.

Before completion specialize by $[u]\mapsto u^{1-c}\chi^{-1}(u)$.
The inverse action contributes
$\Psi^{c-1}\chi(\Psi)=\chi_{\cyc}^{c-1}\chi(\chi_{\cyc})$.
Thus the specialization has representation $V_1(f^*)(\kappa-1)$
twisted by $\chi$, with sign $(-1)^{\kappa-2}\chi(-1)=\sigma$.
In \cite[Theorem~12.5(1)]{Kato} the sum weighted by
$\chi(\sigma')$ selects the $\chi^{-1}$-component after Tate
transport. Hence the localized class has infinitely many
nonzero specializations. By Weierstrass preparation it is
nontorsion over $\Lambda[1/p]$, so the cyclic submodule it
generates survives localization at $(X)$ and flat completion.

\subsection{A common period and the critical values}
Choose a nonzero algebraic vector $\alpha\in S(f^*)$ as in
\cite[\S9.4]{Kato}. We use the same letter on the line
$\operatorname{Fil}^0D_{\rm dR}(V)$ via that identification.
Define the period $\Omega^\sigma$ by
\begin{equation}\label{eq:hw-per}
 \operatorname{per}_{f^*}(\alpha)^\sigma
      =(2\pi i)^{\kappa-1}\Omega^\sigma e^\sigma,
 \qquad \ell_\alpha(x)=\exp^*(x)/\alpha .
\end{equation}
Here $\exp^*$ is the dual exponential. We use $[\,\cdot\,]_p$
for the $p$-adic image of an algebraic number.

For $1\le j\le \kappa-1$ and a finite character $\chi$ of
$\Zp^\times$ with $\chi|_\Delta=\omega^{j-c}$ put
\begin{equation}\label{eq:hw-nodes}
 X_{j,\chi}=\gamma^{j-c}\chi^{-1}(\gamma)-1,\quad
 A_{j,\chi}=\frac{p^{nj}}{\gSum(\chi)}
     \left[\frac{(j-1)!\,L^{(p)}(f,\chi,j)}
                   {(2\pi i)^j\Omega^\sigma}\right]_p .
\end{equation}
Here $p^n$ is the actual conductor, $\gSum(\chi)$ is the $p$-adic
image of $\sum_{u\bmod p^n}\chi(u)\exp(2\pi i u/p^n)$,
and $p^n=\gSum(1)=1$ for the trivial character. The superscript
$(p)$ omits the local factor at $p$ for every twist, even
when twisting lowers the conductor. In particular
\[
 L^{(p)}(f,1,c)=P_{f,p}(p^{-c})L(f,c).
\]
For supercuspidal type every character twist still has
irreducible Weil representation and its local factor is one.

The signs in \cite[(2.13)--(2.14)]{Fan} and
\cite[Theorem~12.5(1), p.~221]{Kato} agree, since
$(-1)^{j-1}\chi(-1)=(-1)^{\kappa-j-1}\chi(-1)=\sigma$.
In Kato's formula dividing $(2\pi i)^{\kappa-j-1}$ by the
coefficient of $e^\sigma$ in \eqref{eq:hw-per} gives
$(2\pi i)^{-j}/\Omega^\sigma$ and proves algebraicity of
the normalized value. Scaling $e^\sigma,\alpha$ by algebraic
numbers $b,d$ scales that value by $b/d$. Comparing one
nonzero endpoint value with \cite[Proposition~2.4]{Fan}
therefore fixes a single algebraic change of period on this
component. At the centre the character sum is the identity.
Reducing the local class modulo $X$ gives
\begin{equation}\label{eq:hw-centre}
               A_{c,1}=a!\,\ell_\alpha(z_p\bmod X).
\end{equation}
The factor $a!$ comes from the modular symbol in \eqref{eq:hw-nodes}.

It is useful to distinguish the two occurrences of the variable
$X$. For $\theta=x^{j-1}\chi^{-1}$ the corresponding map on
$\Lambda$ is
\[
 [u]\longmapsto u^{j-c}\chi^{-1}(u)\quad(u\in\Gamma),
 \qquad [\gamma]-1\longmapsto X_{j,\chi}.
\]
Its inverse in the Galois action contributes
\[
 \Psi^{c-j}\chi(\Psi)
     =\chi_{\cyc}^{\,c-j}\chi(\chi_{\cyc}),
\]
where the two tame characters on the right cancel. Thus
$V_1(f^*)(c)$ specializes with this action to
$V_1(f^*)(\kappa-j)\otimes\chi$. This explains the complementary
index $\kappa-j$ in the period comparison. The evaluation takes
place on the Iwasawa module before completion. Over $R$ we
use only the expansion at $j=c$, $\chi=1$. An arbitrary
element of $K[[X]]$ need not converge at the other points.

The same distinction applies to the Euler factors.
Specializing a factor of $E_S$ gives
$P_{f,q}(q^{-j}\chi(q))$, since
$\chi(\langle q\rangle)=\chi(q)\omega(q)^{c-j}$. Only
invertibility at the central point is used in \eqref{eq:v}.
In particular the restoration of factors away from $p$ in that
formula imposes no division on the critical values at other
characters.

\subsection{Fan's critical interpolation}
With the period just fixed put $\eta=\omega^a$ and take
\begin{equation}\label{eq:fan}
            F(X)=F_{\pi,\eta}\big(\gamma^a(1+X)\big)
\end{equation}
in the multiplicative variable of \cite[(11.5)--(11.7)]{Fan}.
At $X_{j,\chi}$ the test is $x^{j-1}\chi^{-1}$, which has
restriction $\eta$ on $\Delta$. Thus
\cite[Proposition~11.1]{Fan} gives an analytic function
$F$ on the open disk with $F(X_{j,\chi})=A_{j,\chi}$ and
$\|F\|_\lambda=O((1-\lambda)^{1-\kappa})$ for Gauss radii
$\lambda\to1^-$. The translation by $\gamma^a$ preserves
disks about $1$ of radii sufficiently near one. The coefficients
belong to a fixed finite extension by the signed modular
symbol in \cite[\S2 and (11.1)--(11.5)]{Fan}. We enlarge $K$
accordingly. The zeros of $D_c$ are exactly these nodes, each
simple, since the kernel of the logarithm on the open disk
about $1$ consists of the $p$-power roots of unity. In particular
$D_c(X)=X+O(X^2)$, and it satisfies the same growth bound as $F$
by the Gauss norm of the logarithm.

In \S\ref{sec:polynomials} we recover \eqref{eq:fan} as a
limit of polynomials interpolating all $\kappa-1$ critical weights
at once. We first specify which Taylor coefficients of this
limit are to be changed.

\subsection{The Hodge section and the local lift}\label{sec:lift}
The filtration jumps of $V$ and $V^\dagger$ are $-c,c-1$ by
\cite[\S9.4]{Kato}. Write $D=D_{\rm dR}(V)$, $H=\operatorname{Fil}^0D$
and fix any $K$-linear section $\mathfrak s:D/H\to D$.

For supercuspidal $f$ we use the inertia-polar section of
\cite[\S1.3 and Theorem~1.1(a)]{Height}. Let $\mathcal D$ be
the set of fixed lines of nonidentity elements of projective
inertia. If $H\notin\mathcal D$, average the sections with
images in $\mathcal D$, counting each line once. Otherwise
use the other fixed line of the stabilizer of $H$.

For the Hodge height we use \cite[\S6.2.1]{Ben}, with the dual
variable first. The representations are potentially semistable
and \eqref{eq:hw-S} gives condition (S) there. For
$y\in H^1_f(\Qp,V^\dagger)$ write $Y_y$ for the extension
of $K$ by $V^\dagger$. The finite condition and \eqref{eq:hw-S}
give a unique Frobenius-fixed lift of $1$ in $D_{\rm cris}(Y_y)$.
Its dual gives a section $a_y:D\to D_{\dR}(Y_y^\dagger)$.
In this notation the preferred lift of $x\in H^1_f(\Qp,V)$ is
\begin{equation}\label{eq:lift}
             s_y(x)=\exp_{Y_y^\dagger}
               \big(\operatorname{pr}a_y\mathfrak s\log_V(x)\big).
\end{equation}
Here $\operatorname{pr}$ passes to the tangent quotient.
The exponential is an isomorphism onto the finite subspace
for both representations by \eqref{eq:hw-S} and the exact
sequence $0\to K(1)\to Y_y^\dagger\to V\to0$.
This construction allows monodromy and requires no
Frobenius-stable complement to the Hodge filtration.

Use triangular coordinates for mixed extensions with central
cochain $db=-x\cup y$, as in \cite[\S\S4.3--4.10]{Nek}.
Explicitly the cocycle lifting $x$ to $Y_y^\dagger$ has
coordinates $(x(g),b(g)-x(g)(y(g)))$ for the vector-space
splitting of $Y_y$ given by its cocycle. Indeed the action on
$(u,z)\in V\oplus K(1)$ is $(gu,gz-(gu)(y(g)))$.

Let $b_p^0$ denote the central cochain of the preferred lift
\eqref{eq:lift} in these coordinates.

\subsection{The local functional to first order}\label{sec:jet}
Write $H^1_f(\mathbf Q_q,T)$ for the inverse image of the
rational finite condition, and similarly on the dual side.
At $p$ the rational finite subspaces are lines by \eqref{eq:hw-S}
and exponential comparison. They are mutual annihilators by
\cite[Theorems~1.14--1.15]{Nek}.
Take a generator $y_0$ of the free quotient of
$H^1_f(\Qp,T^\dagger)$. Put
\begin{equation}\label{eq:hw-scale}
 L_0(x)=\operatorname{inv}_p(x\cup y_0)=d_\alpha\ell_\alpha(x),
 \qquad
 d_\alpha\mathcal O
   =\big(\ell_\alpha(H^1(\Qp,T))\big)^{-1}.
\end{equation}
Indeed the local pairing on free quotients is unimodular by
Tate duality, and the finite lattices are saturated. Hence
$L_0$ induces an isomorphism from the singular quotient to
$\mathcal O$. Exponential adjunction identifies $d_\alpha$
up to orientation with the evaluation of $\alpha$ on the
Bloch--Kato logarithm of $y_0$. The logarithmic definition
in \cite[\S9.3]{Kato} gives this dual exponential by
\cite[Proposition~II.5]{BerExp}. In particular $d_\alpha\ne0$.
The image in \eqref{eq:hw-scale} is a fractional ideal.

For a class in $\cH/X^2\cH$ represented by $x+Xt$ with $x$ finite,
let $b_p^0$ represent $s_{y_0}(x)$ and prescribe
\begin{equation}\label{eq:hw-jet}
 J^{(1)}(x+Xt)=
  \frac{X}{d_\alpha}\operatorname{inv}_p(\xi\cup b_p^0+t\cup y_0),
 \qquad db_p^0=-x\cup y_0,\qquad dt=-\xi\cup x .
\end{equation}
The last identity follows from \eqref{eq:direction}.
The differentials cancel. Under $x\mapsto x+de$ one may replace
$t$ by $t+\xi\cup e$ and $b_p^0$ by $b_p^0-e\cup y_0$.
Under $y_0\mapsto y_0+de'$ take $b_p^0+x\cup e'$, changing
the cocycle by $-d(t\cup e')$. Choices of coboundaries thus
have no effect. The splitting is linear in $x$ and natural
for scaling $y_0$ by pushout. Scaling $y_0$ also scales
$d_\alpha$, so the prescription is independent of its generator.
On $Xt$ it gives $X\ell_\alpha(t)$. A basis lifting the finite
line and a complementary line therefore extends it to a functional
modulo $X^2$ reducing to $\ell_\alpha$. The only freedom is
multiplication by $1+bX$. Call an $R$-linear functional $J$ on
$\mathcal H$ admissible if it has this reduction modulo $X^2$. These lifts
exist by freeness.

\subsection{The minimal correction}
Write $m=\operatorname{ord}_X z_p$ in the free $R$-module $\cH$
and put $\widetilde z_p=X^{-m}z_p$. Its reduction
$\bar z=\widetilde z_p\bmod X$ is nonzero. If it lies on the
finite line, use the first variation \eqref{eq:hw-jet}. Otherwise
the dual exponential already determines the first nonzero term.
More precisely, define $h$ and $C$ by
\begin{equation}\label{eq:hw-jet-data}
 (h,C(X))=
 \begin{cases}
 (m,\, a! X^m \ell_\alpha(\bar z)),& \ell_\alpha(\bar z)\ne0,\\
 (m+1,\, a! X^{m+1}[X]J^{(1)}(\widetilde z_p)),&
                                     \ell_\alpha(\bar z)=0 .
 \end{cases}
\end{equation}
In the second line the coefficient can vanish. For every
admissible $J$ we have $a!J(z_p)\equiv C\bmod X^{h+1}$, and
$C(0)=F(0)$ by \eqref{eq:hw-centre}. Put
\begin{equation}\label{eq:hw-min}
 \begin{gathered}
 F_{\min}=F+D_c\left[\frac{C-F}{D_c}\right]_{<h},\\
 L^{\min}_{p,\mathfrak s}(f,s)=F_{\min}\big(\exp(p(s-c))-1\big).
 \end{gathered}
\end{equation}
Here $[B]_{<h}$ is the Taylor polynomial through degree $h-1$,
taken to be zero if $h=0$. Thus the multiplier of $D_c$ is
a polynomial in $Y$ supported on the exponents $0,\ldots,h-1$.
For an analytic function $G$ define
\begin{equation}\label{eq:inverse}
 q_N(b)=\frac1{p^N}\sum_{\zeta^{p^N}=1}
     \zeta^{-b}\zeta(G'-F')(\zeta-1),\qquad 0\le b<p^N .
\end{equation}
The nodes in this test belong to the central critical weight.

\begin{theorem}[Minimal interpolation]\label{thm:minimal}
The function $\Fmin$ of \eqref{eq:hw-min} is nonzero, has
all the values \eqref{eq:hw-nodes} and satisfies
$\|\Fmin\|_\rho=O((1-\rho)^{1-\kappa})$ as $\rho\to1^-$.
It is the unique function $F+D_c Q$ with $Q$ a polynomial
of degree $<h$ and central expansion $C$ modulo $X^{h+1}$.

More generally, among analytic functions $G$ over a finite
extension of $K$ with those values and that growth bound,
$G=\Fmin$ if and only if
\begin{equation}\label{eq:tail}
 G\equiv C\pmod{X^{h+1}},\qquad
 \lim_{N\to\infty}\max_{h\le b<p^N}|q_N(b)|_p=0 .
\end{equation}
The admissible functionals on $\cH$ have image
\begin{equation}\label{eq:rows}
 \{a!J(z_p): J\text{ admissible}\}=C+X^{h+1}R .
\end{equation}
In particular some admissible $J$ satisfies
$a!J(z_p)=\Fmin$ in $R$.
\end{theorem}

\begin{proof}
Since $D_c/X$ is a unit at zero and $C(0)=F(0)$, division
determines $Q$ modulo $X^h$, giving \eqref{eq:hw-min}.
The correction vanishes at all critical nodes and has the
required growth. The nonvanishing at the endpoint $j=1$
proved above applies to every interpolant.

\emph{The Fourier criterion.} Enlarge $K$ to contain the given
coefficient field. The functions $G$ under consideration are
precisely
\begin{equation}\label{eq:bounded}
       F+D_c Q,\qquad Q\in\cA_K=\mathcal O[[X]][1/p] .
\end{equation}
Indeed the zeros of $D_c$ are simple, so the quotient
$(G-F)/D_c$ is analytic on the open disk. Grouping terms by
the valuation of their index gives
\[
 \|\Log\|_\rho=\sup_{i\ge0}p^i\rho^{p^i}\asymp(1-\rho)^{-1}.
\]
For the lower bound take a power of $p$ within a factor of
$p$ below the maximizer of $t\rho^t$. The upper bound follows
by maximizing over all real $t>0$. Each logarithmic factor
in \eqref{eq:divisor} has comparable norm near the boundary.
Multiplicativity of Gauss norms gives
$\|D_c\|_\rho\asymp(1-\rho)^{1-\kappa}$, so $Q$ has bounded
coefficients. The converse follows from the same estimates.

At a torsion node, $\zeta D_c'(\zeta-1)=1$. Thus $q_N(b)$
is the inverse Fourier coefficient of $Q(\zeta-1)$.
Orthogonality gives
\begin{equation}\label{eq:compat}
 q_N(b)=\sum_{i=0}^{p-1}q_{N+1}(b+ip^N).
\end{equation}
For a polynomial of degree $<h$ and $p^N>h$ we have
$q_N(b)=[Y^b]Q(Y-1)$, proving the limit in \eqref{eq:tail}.
Conversely, fix $N$ with $p^N>h$ and $b\ge h$ in range.
All lifts of $b$ at level $M>N$ are at least $h$. By iterating
\eqref{eq:compat}, $|q_N(b)|_p$ is at most the maximum in
\eqref{eq:tail} at level $M$. Thus $q_N(b)=0$.
For $b<h$ the remaining coefficients stabilize. Fourier
inversion now gives $Q(\zeta-1)=\sum_{b<h}q_N(b)\zeta^b$
at every torsion node. A nonzero bounded series over $K$ has
only finitely many zeros there by Weierstrass preparation.
Thus $Q$ is a polynomial of degree $<h$, including the zero
polynomial when $h=0$. The central congruence selects $\Fmin$.

\emph{The image of the local functionals.}
Given $B\in C+X^{h+1}R$, start with an admissible $J$. Extend
$\widetilde z_p$ to an $R$-basis of $\cH$ and change its image by
\[
             \frac{B-a!J(z_p)}{a!\,X^m}\in X^{h+1-m}R .
\]
For $h=m+1$ this preserves $J$ modulo $X^2$. For $h=m$ choose
the other basis vector to lift a generator of the finite line
and leave its image fixed. This preserves \eqref{eq:hw-jet}.
In either case the new functional is admissible and realizes
$B$, proving \eqref{eq:rows}.
\end{proof}

\subsubsection{Computing the local coefficient}
Choose a basis $e_f,e_s$ of $\cH$ whose reductions span the
finite line and a complement, with $\ell_\alpha(\bar e_s)=1$.
There is a scalar $\lambda$ given by
$J^{(1)}(e_f)=\lambda X$ modulo $X^2$. In this basis write
\[
 \widetilde z_p=A(X)e_f+B(X)e_s,\qquad
 J(e_f)=\lambda X+O(X^2),\qquad J(e_s)=1+bX+O(X^2).
\]
The coefficient of $X^m$ in $J(z_p)$ is $B(0)$. If it is
zero, $A(0)\ne0$ and the next coefficient is
\[
                     A(0)\lambda+B'(0).
\]
The unconstrained scalar $b$ has disappeared. The two
summands have a simple dependence on the choice of lift.
Replacing $e_f$ by $e_f+uXe_s$ adds $u$ to $\lambda$ and
subtracts $uA(0)$ from $B'(0)$. Their sum is intrinsic by
\eqref{eq:hw-jet}. This also explains why taking just the
derivative of the singular coordinate in an arbitrary basis
would give a different prescription.

For two sections $\mathfrak s,\mathfrak s'$ use the same
basis. In the case $B(0)=0$ the difference of their prescribed
coefficients of degree $m+1$, in the order $\mathfrak s'$
minus $\mathfrak s$, is $a!A(0)(\lambda'-\lambda)$. The
difference of the two minimal functions is exactly
\[
               a!A(0)(\lambda'-\lambda)X^mD_c(X).
\]
Indeed division of the difference of the two polynomials $C$
by $D_c$ gives this multiplier modulo $X^{m+1}$. When
$B(0)\ne0$ the choice of section has no effect on $\Fmin$.

In the case $B(0)=0$ the dependence on the section is
nontrivial. Indeed, write $\eta=\mathfrak s'-\mathfrak s$ in
$\operatorname{Hom}_K(D/H,H)$.
By the formula for the local Hodge height in
\cite[\S6.2.1]{Ben} (cf. \cite[(1.1) and \S1.5]{Height}),
the Kummer logarithm of the difference of the preferred lifts
in \eqref{eq:lift}, for finite classes $x,y$, is, up to the
common orientation sign,
\[
 \big\langle\eta(\log_V x),\log_{V^\dagger}y\big\rangle .
\]
Here the pairing is the de Rham pairing between $H$ and
the tangent quotient for $V^\dagger$.
To see the formula, in $D_{\rm dR}(Y_y)$ the difference of
a filtered lift of $1$ and its Frobenius-fixed lift represents
$\log_{V^\dagger}y$. In the dual extension the image under
$\operatorname{pr}a_y$ of an element of $H$ is its evaluation
on that difference. Exponential adjunction gives the displayed
Kummer logarithm. For $x=\bar e_f$ and $y=y_0$ both logarithms
are nonzero in one-dimensional spaces by \eqref{eq:hw-S}.
The cup product with $\xi$ evaluates the Kummer logarithm
up to the nonzero factor $\pm1/p$. Hence \eqref{eq:hw-jet}
shows that $\lambda'-\lambda$ is a nonzero linear functional
of $\eta$. The space of sections is an affine line, and in
this second case its map to the minimal interpolants is an
affine isomorphism onto
$F_{\min}+KX^mD_c$. The full interpolation space remains
infinite-dimensional by \eqref{eq:bounded}.

These assertions concern a fixed period. Under the change
$(e^\sigma,\alpha)\mapsto(b_0 e^\sigma,d_0\alpha)$ of
\eqref{eq:hw-per}, the class scales by $b_0$ and the
functional in \eqref{eq:hw-jet} by $d_0^{-1}$. Thus $F$, $C$
and $\Fmin$ all scale by $b_0/d_0$.

\subsubsection{The first two corrections}
The indices $j-c$ occur in opposite pairs. Hence
\[
 D_c(X)=\Log(X)\prod_{\nu=1}^{a}
             \left(1-\frac{\Log(X)^2}{\nu^2p^2}\right)
       =X-\tfrac12X^2+O(X^3).
\]
Write $u_n=[X^n](C-F)$. For $h=1$ the correction is $u_1D_c$,
and for $h=2$ it is
$D_c\big(u_1+(u_2+u_1/2)X\big)$. If $h=0$, the common value
at the centre suffices. Each formula follows by solving the
coefficient equations in increasing degree. In particular,
when $h=1$ and the first variation vanishes, the prescription
subtracts $F'(0)D_c$ even though $C$ is zero.

\subsection{The first nonzero coefficient}\label{sec:hw-leading}

If $C\ne0$ in \eqref{eq:hw-jet-data}, the order $n$ is $h$
and the leading coefficient in $s-c$ is $p^h[X^h]C$.
If $C=0$, put
\[
  b_i=[X^i](F/D_c),\qquad
  n=1+\min\{i\ge h:b_i\ne0\}.
\]
The quotient is regular at zero. By \eqref{eq:hw-min},
$F_{\min}=D_c\sum_{i\ge h}b_iX^i$ there, so the minimum
exists by nonvanishing. The order is $n$ and the leading
coefficient is $p^n b_{n-1}$. In particular when $C=0$ the
first-order local condition alone does not specify that term.

\section{Signed modular symbols and the critical values}\label{sec:curves}

We begin with the period used in the elliptic curve case.
We then compute \eqref{eq:hw-nodes} for general $\kappa$ by a
finite Fourier transform of the modular symbol.

\subsection{N\'eron normalization}\label{sec:neron}
Let $E/\Q$ have absolutely irreducible $E[p]$. We allow any local type at $p$.
Take $c=1$, the newform of $E$, and $T=T_pE$ with the
principal polarization. Let $\alpha$ be a N\'eron differential
and $a^+$ a primitive plus cycle with $\Omega_0=\int_{a^+}\alpha>0$.
Use the dual basis on the plus Betti line. The same rational
modular parametrization transports the Betti, de Rham and
\'etale data. Thus $(2\pi i)\Omega^+=\Omega_0$ in
\eqref{eq:hw-per}, with no need to assume that the Manin
constant is a unit. The full real period differs by a power
of two. For $\chi|_\Delta=1$ the values are
\[
 A_{1,\chi}=\frac{p^n}{\gSum(\chi)}
         \left[\frac{L^{(p)}(E,\chi,1)}{\Omega_0}\right]_p,
 \qquad D_1(X)=\log(1+X).
\]

Write $\log_\alpha E(\Qp)=p^l\Zp$ and
choose $y_0$ with logarithm $p^l$. Then $d_\alpha=\pm p^l$
by exponential adjunction in \eqref{eq:hw-scale}, with
$V^\dagger=V=V_pE$ via the polarization. In this normalization
$L^{\min}_{p,\mathfrak s}(E,s)$ denotes $L^{\min}_{p,\mathfrak s}(f,s)$.

\subsection{The newvector on the units}
Return to weight $\kappa=2c$. We use the conventions of
\cite[\S\S2.1--2.2]{Fan}, retaining the conductor, sign and
power of $p$ in the finite transform.

For a Fourier series $v(z)=\sum_{m\ge1}a_m(v)e^{2\pi imz}$
write $a_m(U_pv)=a_{pm}(v)$ and $V_pv(z)=v(pz)$. Put
\begin{equation}\label{eq:depleted}
 f^{[p]}=(1-V_pU_p)f=\sum_{p\nmid m}a_m(f)e^{2\pi imz}.
\end{equation}
Since $U_pV_p=1$, we have $U_pf^{[p]}=0$. Take the additive
character of conductor $\Zp$ and normalize the Whittaker
newvector to have value one at the identity. In the Kirillov
model its restriction to $\Zp^\times$, extended by zero, is
$\mathbf 1_{\Zp^\times}$. The corresponding vector $v_h$
has classical realization \eqref{eq:depleted} with the tame
newvector fixed, by \cite[(2.4)--(2.5)]{Fan}. This explains
our uniform Euler convention. Twisting the displayed Fourier
series always gives the Dirichlet series for $L^{(p)}$,
including when the twist of the original local representation
has smaller conductor. In the supercuspidal case the newvector
itself has this support.

\subsection{Periods of translates}
Let $D_0=\{0\}-\{\infty\}$. For a divisor $D$ of degree zero
on the rational cusps let $D^-$ be obtained by negating each
cusp. For $\deg P\le d$ use
\[
 c_v(\{b\}-\{b'\},P)=\int_{b'}^b v(z)P(z)\,dz,\qquad
 \langle D,P\rangle_v^\sigma=
 \left[\frac{c_v(D,P)+\sigma c_v(D^-,P(-z))}
                 {2\Omega^\sigma}\right]_p .
\]
Here and below the rational comparison of \cite[(2.1)]{Fan}
uses the rescaling in \S\ref{sec:construct}. We first take
rational vectors and algebraic polynomials and then extend
linearly. For $q=p^n$, $n\ge0$, define
\begin{equation}\label{eq:symbol}
 m_{n,i}(b)=
 \left\langle\{-b/q\}-\{\infty\},(qz+b)^i
                              \right\rangle_{f^{[p]}}^\sigma,
                       \qquad 0\le i\le d .
\end{equation}
Translation by one shows that this depends only on $b\bmod q$.
Reflection gives $m_{n,i}(-b)=\sigma(-1)^i m_{n,i}(b)$.

Two further properties will control the limit. We have
\begin{equation}\label{eq:symbolsum}
        \sum_{\nu=0}^{p-1}m_{n+1,i}(b+\nu p^n)=0,\qquad
               |m_{n,i}(b)|_p\le B .
\end{equation}
For the sum use the substitution $w=pz+\nu$. The endpoint
becomes $-b/p^n$, the polynomial becomes $(p^nw+b)^i$,
and summing the forms gives
$p^{-1}\sum_\nu f^{[p]}((w-\nu)/p)=U_pf^{[p]}(w)=0$.
The reflected terms give the same identity. For the bound,
decompose a path between cusps into unimodular paths. There
are finitely many orbits at the fixed level of $f^{[p]}$.
The integral action on homogeneous polynomials of degree $d$
preserves their coefficient lattice. The maximum over orbit
representatives and monomials bounds every sum, independently
of the length of the path, by \cite[Lemma~2.3]{Fan}.

For the comparison with character families we also keep track
of the vectors before applying the period. Let $U_f^\sigma$
be the signed Banach realization of \cite[\S2.1]{Fan} and
$M^\sigma$ its continuous period with the above normalization.
On the algebraic vectors it sends $P(x)\otimes v$ to
$\langle D_0,P(-z)\rangle_v^\sigma$. Write
\[
  g_{n,b}=\begin{pmatrix}p^n&b\\0&1\end{pmatrix},\qquad
  \mathbf m_{n,i}(b)=(-x)^i\otimes g_{n,b}v_h.
\]
Then $M^\sigma(\mathbf m_{n,i}(b))=m_{n,i}(b)$. Indeed
$g_{n,b}^{-1}D_0$ is the divisor in \eqref{eq:symbol}, and
transport of the polynomial gives $(qz+b)^i$. The vectors
themselves satisfy \eqref{eq:symbolsum}, with a possibly
larger $B$, by \cite[(2.8)--(2.9)]{Fan}. For example,
$\mathbf m_{n,i}(b)$ is the translate by $g_{n,b}$ of
$(b-p^nx)^i\otimes v_h$, which gives boundedness in the
invariant norm.

\subsection{The finite character calculation}
For a character of conductor $q$ put
\begin{equation}\label{eq:algvector}
 v^{\rm alg}_{\chi,i}=x^i\otimes
       \sum_{b\bmod q}^{\times}\chi^{-1}(b)g_{n,b}v_h .
\end{equation}
At $q=1$ this means $x^i\otimes v_h$. If $A_u=\operatorname{diag}(u,1)$
for $u\in\Zp^\times$, the smooth factor is transformed by
permuting $b\mapsto ub$ and the algebraic factor by $u^{-i}$.
Consequently
\[
      A_u v^{\rm alg}_{\chi,i}
           =\chi(u)u^{-i}v^{\rm alg}_{\chi,i}.
\]
The inverse character occurs in the Mellin test
$x^i\chi^{-1}$. On our component $\chi(-1)=(-1)^{i-a}$, so
the sign $(-1)^i\chi(-1)$ is always $\sigma$.

\begin{lemma}[{\cite[Proposition~2.4]{Fan}}]\label{lem:critical}
For the period of \eqref{eq:hw-per} and these characters,
\begin{equation}\label{eq:symbolvalue}
 M^\sigma(v^{\rm alg}_{\chi,i})=
       (-1)^i\sum_{b\bmod q}^{\times}\chi^{-1}(b)m_{n,i}(b)
       = A_{i+1,\chi}.
\end{equation}
\end{lemma}
\begin{proof}
The first sign converts $(-x)^i$ into $x^i$. In the weighted
sum the reflected integral contributes exactly the unsigned
one, since $\sigma(-1)^i\chi(-1)=1$. For $q>1$ let $g(\chi)$
be the complex Gauss sum corresponding to $\gSum(\chi)$.
On the path $z=-b/q+iy$, the additive Fourier transform is
\[
 \sum_{b\bmod q}^{\times}\chi^{-1}(b)e^{-2\pi imb/q}
       =\chi(-m)g(\chi^{-1})=\frac{q\chi(m)}{g(\chi)}
                 \qquad (p\nmid m).
\]
The factor from the polynomial is $(q\sqrt{-1}\,y)^i$.
Integrating downwards from infinity, with
$dz=\sqrt{-1}\,dy$, gives the weighted unsigned integral
\[
       (-1)^i\,\frac{q^{i+1}}{g(\chi)}
          \frac{i!\,L^{(p)}(f,\chi,i+1)}{(2\pi\sqrt{-1})^{i+1}}.
\]
One can first take the Mellin integral in a half-plane of
absolute convergence and then use cuspidality at both ends.
For $q=1$ the additive sum is one and the same integral
applies. Dividing by the period and applying the first sign
gives \eqref{eq:hw-nodes}.
\end{proof}

\subsection{Separating the conductors}\label{sec:layers}
Denote the character defining $A_i(\zeta)$ in \eqref{eq:singlepoly}
by $\chi_{i,\zeta}$.
If $\zeta=1$ the conductor is $1$ when $i\equiv a\bmod p-1$
and $p$ otherwise. Thus, for example, the central value
$A_a(1)$ uses the single vector with $n=0$. For $\zeta$ of
exact order $p^r>1$ the conductor is $p^{r+1}$, since
$\log_p(\gamma)=p$.

Let $[u]_n$ be any integer representing $u\bmod p^n$. For
$r\ge1$ define, as in \cite[(11.1)--(11.4)]{Fan},
\begin{equation}\label{eq:alllayers}
 \begin{aligned}
 b_{i,r}(t)&=(-1)^i\sum_{\delta\in\Delta}\delta^{a-i}
         m_{r+1,i}\big([\delta\gamma^t]_{r+1}\big),
                              &&0\le t<p^r,\\
 S_{i,r}(Z)&=\sum_{t=0}^{p^r-1}b_{i,r}(t)Z^t .
 \end{aligned}
\end{equation}
For fixed $\delta$ the lifts of $t\bmod p^{r-1}$ correspond
bijectively to the lifts of $\delta\gamma^t\bmod p^r$ to
modulus $p^{r+1}$, since
$\gamma^{p^{r-1}}\equiv1+p^r\bmod p^{r+1}$. Thus
\begin{equation}\label{eq:allfibre}
 |b_{i,r}(t)|_p\le B,\qquad
 \sum_{\nu=0}^{p-1}b_{i,r}(t+\nu p^{r-1})=0
                          \quad(0\le t<p^{r-1})
\end{equation}
by \eqref{eq:symbolsum}. For a root of exact order $p^r$,
write each unit modulo $p^{r+1}$ as $\delta\gamma^t$.
Its weight in \eqref{eq:symbolvalue} is
$\delta^{a-i}\zeta^t$. We obtain
\begin{equation}\label{eq:exactorder}
 S_{i,r}(\zeta)=
 \begin{cases}
 A_i(\zeta),&\ord(\zeta)=p^r,\\
 0,&\zeta^{p^{r-1}}=1 .
 \end{cases}
\end{equation}
The second line follows from the zero sums in
\eqref{eq:allfibre}. In particular the positive levels cannot
supply $A_i(1)$ by extending a tame character to a higher
modulus in the sum. This value has to be inserted separately.

\section{Finite interpolation in every critical weight}
\label{sec:polynomials}

\subsection{Interpolation at a fixed weight}
Fix $0\le i\le d$ and $N\ge0$, with $M=p^N$.
The polynomial \eqref{eq:singlepoly} in the multiplicative
variable $Z$ on $|Z-1|_p<1$ is the unique polynomial of degree
less than $M$ taking the values $A_i$ on $\mu_M$.
All coefficients are in the fixed field $K$. Indeed
\eqref{eq:alllayers} and \eqref{eq:exactorder} give Galois
equivariance on each set of roots, and the single value at
one belongs to $K$ by \eqref{eq:symbolvalue}.

For $r\ge0$ use $H_r$ as defined in the introduction.
At $Z=\zeta$ with $\zeta^{p^r}=1$ the numerator and
denominator have the same nonzero derivative, so $H_r$ is
regular there with value one. It vanishes at every other
$p$-power root of unity. For $r\le N$ we have
\[
 \frac{H_r(Z)}{H_N(Z)}
       =p^{r-N}\sum_{v=0}^{p^{N-r}-1}Z^{vp^r}.
\]
On $\mu_M$ this is the indicator of $\mu_{p^r}$. Multiplying
by $S_{i,r}$ and using \eqref{eq:exactorder} selects exactly
the roots of order $p^r$. Each product has degree less than
$M$. Including the term at one proves the identity
\begin{equation}\label{eq:kernel}
 H_N(Z)P_{i,N}(Z)=A_i(1)H_0(Z)+\sum_{r=1}^N H_r(Z)S_{i,r}(Z).
\end{equation}
This is the polynomial interpretation following
\cite[(11.8)]{Fan}. The denominator $M$ in
\eqref{eq:singlepoly} makes a bound obtained by estimating
the individual Fourier summands too large to prove convergence.
The zero sums in \eqref{eq:allfibre} give the necessary saving.

\subsection{A uniform estimate on a closed disk}
For $0<\rho<1$ let $\|\ \|_\rho$ denote the Gauss norm
on $|Z-1|_p\le\rho$. Write $\Phi_{p^r}$ for the cyclotomic
polynomial of index $p^r$. Let $m=p^{r-1}$. For each $t<m$
the polynomial
\[
            \sum_{\nu=0}^{p-1} b_{i,r}(t+\nu m)T^\nu
\]
vanishes at $T=1$. On division by $T-1$ the coefficient of
$T^\nu$ is $-\sum_{j=0}^\nu b_{i,r}(t+jm)$ for
$0\le\nu\le p-2$. Substituting $T=Z^m$ and summing with
weights $Z^t$ gives
\begin{equation}\label{eq:fibredivide}
 S_{i,r}(Z)=(Z^m-1)R_{i,r}(Z),\qquad
                  |[Z^t]R_{i,r}|_p\le B\quad\text{for all }t.
\end{equation}
Since $\|Z\|_\rho=1$ this is also a bound for
$\|R_{i,r}\|_\rho$. Now
\[
 \Phi_{p^r}(Z)H_r(Z)S_{i,r}(Z)=p^r\log Z\,R_{i,r}(Z).
\]
Multiplicativity of the Gauss norm and
$\|\Phi_{p^r}\|_\rho\ge|\Phi_{p^r}(1)|_p=p^{-1}$ give
\begin{equation}\label{eq:kernelbound}
          \|H_rS_{i,r}\|_\rho\le Bp^{1-r}\|\log Z\|_\rho.
\end{equation}
Thus the fixed-weight series of \cite[(11.5)]{Fan} satisfies
\begin{align}
 F_i(Z)&=A_i(1)H_0(Z)+\sum_{r\ge1}H_r(Z)S_{i,r}(Z),
                                            \label{eq:singlelimit}\\
 \|F_i-H_NP_{i,N}\|_\rho&\le Bp^{-N}\|\log Z\|_\rho .
                                            \label{eq:singletail}
\end{align}
For large $N$, $Z^M=\exp(M\log Z)$ on this disk and
$\|M\log Z\|_\rho$ tends to zero. Indeed the iterates of
$Z\mapsto Z^p$ enter the disk of convergence of the exponential
uniformly, by the binomial theorem. Hence
$H_N=(M\log Z)/(\exp(M\log Z)-1)$ tends uniformly to one,
and $P_{i,N}$ tends to $F_i$. In particular $F_i(\zeta)=A_i(\zeta)$.

The same proof in the invariant Banach norm applies to the
vectors underlying $S_{i,r}$, using \eqref{eq:symbolsum};
cf. \cite[\S11.2]{Fan}. The continuous period may therefore be
applied either before or after passage to the limit.

\subsection{Combining the weights}
Use \eqref{eq:weights}.
At $Y=\beta_i\zeta$
we have $w=i$ and $Y_i=\zeta$. In our coordinate
\cite[(11.6)]{Fan} reads
\begin{equation}\label{eq:fanweights}
  F(X)=\sum_{i=0}^d\lambda_i(w)F_i(Y_i),\qquad
  D_c(X)=\Log(X)\lambda_a(w).
\end{equation}
The Lagrange polynomials take care of the algebraic weight
and the $F_i$ take care of the finite characters. This gives
all the values in \eqref{eq:hw-nodes}.

For $\rho$ close enough to one each map $Y\mapsto Y_i$
preserves the disk of radius $\rho$ about one.
Since $\|H_0\|_\rho=\rho^{-1}\|\log Z\|_\rho$, the bounds
above yield
\[
 \|F\|_\rho\ll
    \max(1,\|\Log\|_\rho)^{d+1}\ll(1-\rho)^{1-\kappa}.
\]
The factor of degree $d$ comes from combining the weights.
This is the growth estimate in \cite[Proposition~11.1]{Fan}.
Equivalently, the Mahler coefficients of the corresponding
distribution grow at most polynomially of degree $d+1$;
the order interpretation follows from
\cite[proof of Proposition~11.1]{Fan}. The same estimate holds
for $F_{\min}$ by Theorem~\ref{thm:minimal}.

\subsection{One polynomial for all the critical values}
At level $N$ each set $\beta_i\mu_M$ is a fibre of $Y\mapsto
Y^M$. The numbers $\beta_i^M$ are distinct, since their
logarithms are $Mp(i-a)$. Introduce the polynomials
\[
 \lambda_{i,N}(Y)=\prod_{\substack{0\le j\le d\\j\ne i}}
                 \frac{Y^M-\beta_j^M}{\beta_i^M-\beta_j^M}.
\]
The same separation of variables now gives a finite formula
for the entire construction.

\begin{proposition}[Finite interpolation]\label{prop:finite}
For $N\ge0$ put
\begin{equation}\label{eq:allpoly}
 \mathcal P_N(X)=\sum_{i=0}^d
        \lambda_{i,N}(Y)P_{i,N}(Y_i),\qquad
 D_{c,N}(X)=\frac{Y^M-1}{M}\lambda_{a,N}(Y).
\end{equation}
The polynomial $\mathcal P_N$ is the unique polynomial of
degree $<(\kappa-1)M$ taking the value $A_i(\zeta)$ at
$X=\beta_i\zeta-1$ for all $0\le i\le d$, $\zeta^M=1$.
The unique polynomial with these values, congruent to $C$
modulo $X^{h+1}$ and of degree $<(\kappa-1)M+h$, is
\begin{equation}\label{eq:hermite}
 \mathcal P_N^{\min}(X)=\mathcal P_N(X)+D_{c,N}(X)
       \left[\frac{C(X)-\mathcal P_N(X)}{D_{c,N}(X)}\right]_{<h}.
\end{equation}
On every strict closed subdisk,
$\mathcal P_N\to F$ and $\mathcal P_N^{\min}\to\Fmin$.
\end{proposition}

\begin{proof}
The value of $\lambda_{i,N}$ on the $j$-th fibre is the
Kronecker symbol $\delta_{ij}$. The degree of each summand
of $\mathcal P_N$ is at most $dM+M-1$. This proves the first
assertion by counting the distinct points. The product of
their linear factors is a nonzero constant times $D_{c,N}$.
At $X=0$ the factor $(Y^M-1)/M$ has derivative one and
$\lambda_{a,N}(1)=1$. Thus $D_{c,N}/X$ is a unit with
constant coefficient one. As $\mathcal P_N(0)=C(0)$, the
quotient inside the brackets is regular there. Its truncation
imposes the prescribed congruence. The difference between
two solutions is divisible by $X^h D_{c,N}$, whose degree
is exactly the strict upper bound in the assertion.

Finally, on a fixed strict closed disk,
\[
 \frac{Y^M-\beta_j^M}{M}\longrightarrow \Log(X)-(j-a)p,
 \qquad
 \frac{\beta_i^M-\beta_j^M}{M}\longrightarrow(i-j)p .
\]
The second limit is nonzero for $i\ne j$. Thus
$\lambda_{i,N}\to\lambda_i(w)$ and $D_{c,N}\to D_c$.
Enlarge the disk slightly if necessary to include the
finitely many translated disks for the $Y_i$. Using
\eqref{eq:singlelimit} gives $\mathcal P_N\to F$.
After cancellation of $X$, each coefficient below degree
$h$ of the quotient in \eqref{eq:hermite} is a polynomial
in finitely many coefficients of its numerator and
denominator, because the new denominator has constant term
one. These coefficients therefore converge. The degrees of
the truncations are bounded independently of $N$, which
proves the last assertion.
\end{proof}

\subsection{Weights two and four}
For $\kappa=2$ there is one fibre, $\mathcal P_N=P_{0,N}(Y)$ and
$D_{1,N}=(Y^M-1)/M$. For $\kappa=4$ put $t=\Log(X)/p$.
The three terms of \eqref{eq:fanweights} give
\[
 F(X)=\frac{t(t-1)}2 F_0(\gamma Y)
       +(1-t^2)F_1(Y)+\frac{t(t+1)}2 F_2(\gamma^{-1}Y).
\]
In particular,
\begin{equation}\label{eq:weightfour}
 F'(0)=F_1'(1)+
             \frac{F_2(\gamma^{-1})-F_0(\gamma)}{2p}.
\end{equation}
Here $F_1'$ is the derivative in the multiplicative variable.
The last two values are limits of the polynomials for $j=3$
and $j=1$ evaluated away from torsion. Even though
$F(0)=A_1(1)$, the polynomial for $j=2$ alone omits this
part of the derivative. If $h=1$, the function to add is
\[
    \big([X]C-F'(0)\big)\Log(X)\left(1-\Log(X)^2/p^2\right).
\]
Both the missing term and the factor $1-\Log(X)^2/p^2$
come from the other two critical weights.

\subsection{Taylor coefficients from finite character values}
The preceding limit gives a formula for any fixed number of
Taylor coefficients in the variable of the $p$-adic $L$-function.
We record it also for the case $C=0$, in which the leading term
can lie beyond the prescribed degrees.

Write $u=s-c$ and $t_i=\gamma^{a-i}$. For $\nu\ge0$ set
\begin{equation}\label{eq:power}
 T_{i,N}(\nu)=\sum_{b=0}^{p^N-1}c_{i,N}(b)t_i^b b^\nu,\qquad
 T_i(\nu)=\lim_{N\to\infty}T_{i,N}(\nu),
\end{equation}
with $b^0=1$ also at $b=0$. These are ordinary power sums of
the inverse Fourier coefficients. In particular the entries
of \eqref{eq:power} at finite level are determined by the
values in \eqref{eq:hw-nodes}. To compute them from the
modular symbols one can instead use the polynomial identity
\eqref{eq:kernel}, which gives
\[
 c_{i,N}(b)=\frac{A_i(1)}{p^N}
              +\sum_{r=1}^{N}p^{r-N}b_{i,r}(b\bmod p^r).
\]
This formula involves only the chosen coefficient field.

\begin{proposition}\label{prop:taylor}
The limits in \eqref{eq:power} exist, with error
$O_{i,\nu}(p^{-N})$ in $p$-adic absolute value for fixed
$i,\nu$. Put $\lambda_{i,j}=[u^j]\lambda_i(a+u)$ and
$q_b=[Y^b]Q_{\min}(Y-1)$. Then, for $n\ge0$,
\begin{align}
 [u^n]L^{\min}_{p,\mathfrak s}(f,c+u)
  &=\sum_{i=0}^d\sum_{\nu=0}^n
     \lambda_{i,n-\nu}\frac{p^\nu}{\nu!}T_i(\nu)
                                                 \label{eq:taylor}\\
  &\quad+p\sum_{\nu=0}^{n-1}
     \lambda_{a,n-1-\nu}\frac{p^\nu}{\nu!}
                    \sum_{0\le b<h}q_b b^\nu .\notag
\end{align}
The second line is zero if $n=0$ or $h=0$. The $h$ equations
for $1\le n\le h$ with left side $[u^n]C(\exp(pu)-1)$
determine the $q_b$ uniquely.
\end{proposition}

\begin{proof}
On a fixed strict closed disk about one,
$\|H_N-1\|_\rho=O_\rho(p^{-N})$ by the expansion of
$v/(\exp(v)-1)$ at $v=0$ applied to $v=p^N\log Z$.
Here $\|H_N^{-1}\|_\rho=1$ for all large $N$.
It follows from \eqref{eq:singletail} that
$\|F_i-P_{i,N}\|_\rho=O_\rho(p^{-N})$. Take
$\rho\ge p^{-1}$. The map $u\mapsto t_i\exp(pu)$ sends
$|u|_p\le1$ into this disk since $p$ is odd. By expanding
each monomial of $P_{i,N}$ we get
\[
 [u^\nu]P_{i,N}(t_i\exp(pu))
           =\frac{p^\nu}{\nu!}T_{i,N}(\nu).
\]
The coefficient on the left tends to that of
$F_i(t_i\exp(pu))$ with the stated norm bound. For fixed
$\nu$ division by $p^\nu/\nu!$ changes only the constant.
This proves the first assertion.

At $X=\exp(pu)-1$, equations \eqref{eq:fanweights} and
\eqref{eq:hw-min} give
\[
 \sum_{i=0}^d\lambda_i(a+u)F_i(t_i\exp(pu))
       +pu\lambda_a(a+u)\sum_{0\le b<h}q_b\exp(pbu).
\]
Taking coefficients gives \eqref{eq:taylor}. Finally,
$\lambda_a(a)=1$, so the second line of \eqref{eq:taylor}
for $1\le n\le h$ is a triangular system for the power sums
$\sum_b q_b b^\nu$ for $0\le\nu<h$, with diagonal entries
$p^{\nu+1}/\nu!$. The matrix $(b^\nu)_{0\le\nu,b<h}$ is
invertible over $K$. This recovers exactly the polynomial
in \eqref{eq:hw-min}. Neither matrix needs to be invertible
over $\mathcal O$.
\end{proof}

For instance, if $h=1$ then $q_0=[X]C-F'(0)$. For $h=2$
the first derivative determines $q_0+q_1$ and the second
determines $q_1$. The moment equations use only the derivatives
required by the local class. Once they are solved, the higher
coefficients in \eqref{eq:taylor} require no further choice of
local functional.

\section{Recovering the correction from torsion derivatives}
\label{sec:criterion}

The criterion \eqref{eq:tail} involves the derivatives of
$F$. We show how to replace them by the critical values
through level $N$, with an error tending to zero uniformly
in the Fourier index. The terms from $i\ne a$ in
\eqref{eq:weightfour} have analogues in every higher weight.

\subsection{The contributions of the other weights}
Keep the notation of \eqref{eq:weights} and write
$t_i=\beta_i^{-1}=\gamma^{a-i}$. A prime on $\lambda_i$
means differentiation in $w$, and a prime on $F_i$ means
differentiation in $Z$. At $Y=\zeta\in\mu_{p^\infty}$ we
have $w=a$, $\lambda_a'(a)=0$ by symmetry and
$Y\,dw/dY=1/p$. Differentiating \eqref{eq:fanweights} gives
\begin{equation}\label{eq:atroot}
 \zeta F'(\zeta-1)=\zeta F_a'(\zeta)+
          \frac1p\sum_{i\ne a}\lambda_i'(a)F_i(t_i\zeta).
\end{equation}
Thus only the term with $i=a$ requires the derivative of a
fixed-weight series. The other terms require its values at
translates of the same finite group.

At these nodes $H_N(t_i)=M(a-i)p/(t_i^M-1)$ for $i\ne a$.
We estimate the difference between the finite-data test
\eqref{eq:gentest} and \eqref{eq:inverse}.
\begin{theorem}\label{thm:estimate}
Let $B$ be as in \eqref{eq:allfibre} and set
\[
   B_{\kappa}=B\max\big(\{1\}\cup
         \{|(a-i)\lambda_i'(a)|_p:0\le i\le d,\ i\ne a\}\big).
\]
For every analytic $G$ on the component,
\begin{equation}\label{eq:estimate}
    |\mathcal R_N(b;G)-q_N(b)|_p\le B_{\kappa}p^{-N}
                                      \qquad (0\le b<M).
\end{equation}
Among functions with the values and growth of
Theorem~\ref{thm:minimal}, $\Fmin$ is characterized by
\[
 G\equiv C\pmod{X^{h+1}},\qquad
       \lim_{N\to\infty}\max_{h\le b<p^N}|\mathcal R_N(b;G)|_p=0.
\]
For $G=\Fmin$ and $p^N>h$ we have
\[
 \left|\mathcal R_N(b;G)-[Y^b]Q_{\min}(Y-1)\right|_p
                      \le B_{\kappa}p^{-N}\qquad(0\le b<p^N).
\]
\end{theorem}

\begin{proof}
By \eqref{eq:inverse} the difference on the left of
\eqref{eq:estimate} is independent of $G$. We compute it
using \eqref{eq:atroot}. For a polynomial $P(Z)=\sum d_u Z^u$
we will repeatedly use the identity
\begin{equation}\label{eq:fold}
 \mathcal D_{N,b}\big(\zeta\mapsto P(t\zeta)\big)
               =\sum_{u\equiv b\bmod M} d_u t^u .
\end{equation}
For $|t|_p=1$ this operation is bounded by the largest
coefficient norm, even though $|1/M|_p=p^N$.

\emph{The central term.}
At $Z=\zeta(1+v)$ with $\zeta^M=1$ one has
\[
 H_N(Z)=\frac{M\log(1+v)}{(1+v)^M-1}
       =1-\frac M2v+O(v^2).
\]
Thus the inverse Fourier coefficient of $\zeta(H_NP_{a,N})'(\zeta)$
is $(b-M/2)c_{a,N}(b)$. For $r>N$ we have $S_{a,r}(\zeta)=0$
and $H_r(\zeta)=1$. Differentiating \eqref{eq:singlelimit}
with \eqref{eq:kernel} and using \eqref{eq:fold}, the
remaining contribution of $\zeta F_a'(\zeta)$ is
\begin{equation}\label{eq:centraltail}
     \sum_{r>N}\ \sum_{\substack{0\le u<p^r\\u\equiv b\bmod M}}
                                      u\,b_{a,r}(u).
\end{equation}
Termwise differentiation is valid by uniform convergence on
a slightly larger closed disk containing all the nodes in
question. At each $r$ partition the inner sum into fibres
$u=v+\nu p^{r-1}$ with $0\le v<p^{r-1}$. Since $M\mid p^{r-1}$,
each fibre is complete. The terms in $v$ sum to zero by
\eqref{eq:allfibre}. Each term left has norm at most
$Bp^{1-r}$, and the sum over $r>N$ has norm at most $Bp^{-N}$.

\emph{A term away from the centre.}
Fix $i\ne a$. On $\mu_M$ we have $H_N(t_i\zeta)=H_N(t_i)$.
Hence $H_NP_{i,N}$ gives precisely $H_N(t_i)t_i^bc_{i,N}(b)$
after the transform. For $r>N$, $M\mid p^{r-1}$ gives
$\Phi_{p^r}(t_i\zeta)=\Phi_{p^r}(t_i)$. Consequently
\[
 (H_r S_{i,r})(t_i\zeta)
       =\frac{p^r(a-i)p}{\Phi_{p^r}(t_i)}R_{i,r}(t_i\zeta).
\]
Since $t_i=\exp((a-i)p)$, the valuations of $t_i^{p^r}-1$
and $t_i^{p^{r-1}}-1$ differ by one. In particular
$|\Phi_{p^r}(t_i)|_p=p^{-1}$. By \eqref{eq:fibredivide}
and \eqref{eq:fold}, the Fourier coefficient of this last
display, multiplied by $\lambda_i'(a)/p$, has norm at most
\[
              Bp^{1-r}|(a-i)\lambda_i'(a)|_p .
\]
Taking the maximum over $r>N$ and over all contributions
proves \eqref{eq:estimate}. The characterization follows
from \eqref{eq:tail}, proving Theorem A together with
Theorem~\ref{thm:minimal}. For $\Fmin$ the exact Fourier
coefficients $q_N(b)$ are those of $Q_{\min}(Y-1)$ once
$M>h$, giving the final bound.
\end{proof}

\subsection{A supercuspidal elliptic curve}\label{sec:elliptic}
We specialize the test to the setting of Theorems A--D.
Let $E$ be as in \S\ref{sec:neron}, supercuspidal at $p$.
Use the inertia-polar section and omit $\mathfrak s$ from the
notation. All character twists still have trivial Euler factor
at $p$. On the component $\cW$ trivial on $\Delta$, write
$\zeta=\chi^{-1}(\gamma)$. Thus $Y=\zeta$ and
\begin{equation}\label{eq:critical}
 A_\zeta=A_{1,\chi}=\frac{p^n}{\gSum(\chi)}
                      \left[\frac{L(E,\chi,1)}{\Omega_0}\right]_p .
\end{equation}
The twist multiplies $a_\ell$ by $\chi(\ell)$ at good primes
$\ell\ne p$. We work over $\Qp$ or a finite extension.

In the notation of \S\ref{sec:layers} we write $A_\zeta$
for $A_0(\zeta)$ and $P_N$ for $P_{0,N}$. Thus
$F(X)=\lim_N P_N(1+X)$ by Proposition~\ref{prop:finite}.
With $h$ and $C$ as in \eqref{eq:hw-jet-data}, the general
construction specializes to
\begin{equation}\label{eq:min}
 \Fmin=F+\Log Q_{\min},\qquad
 Q_{\min}=\left[\frac{C-F}{\Log}\right]_{<h},\qquad
 L_p^{\min}(E,s)=\Fmin\big(\exp(p(s-1))-1\big).
\end{equation}
The brackets take the terms of degrees $0,\ldots,h-1$ at zero,
with empty sum zero.

\subsubsection{The plus symbol}
We now use $a$ as a residue index and $j$ as the depth of
a finite character on $\Gamma$. In the period of
\eqref{eq:critical}, let $\Phi(t)$ be the plus modular symbol of
$f$ on $\{t\}-\{\infty\}$. The period change from \cite{Fan}
replaces $2\pi i\,\Omega_f^+$ by $\Omega_0$ on the whole
component. We use $U_p f=0$, so that the depleted form is $f$.
For $j\ge1$ set
\begin{equation}\label{eq:layers}
 \begin{aligned}
 b_j(a)&=\sum_{\delta\in\Delta}
     \Phi\left(-\frac{[\delta\gamma^a]_{j+1}}{p^{j+1}}\right),
                  &&0\le a<p^j,\\
 S_j(Y)&=\sum_{a=0}^{p^j-1} b_j(a)Y^a .
 \end{aligned}
\end{equation}
Brackets in the numerator mean residue representatives modulo
$p^{j+1}$. These are the coefficients $b_{0,j}(a)$ of
\eqref{eq:alllayers}, in $\Qp$ by the rational plus structure.
In particular $|b_j(a)|_p\le B$ and
\begin{equation}\label{eq:fibre}
 \sum_{k=0}^{p-1} b_j(a+kp^{j-1})=0
                  \qquad (0\le a<p^{j-1}).
\end{equation}
An exact order $p^j$ root corresponds to conductor $p^{j+1}$.
For such a root $\zeta$, finite Fourier evaluation gives
$S_j(\zeta)=A_\zeta$ by \cite[Proposition~2.4]{Fan}.

With $Y=1+X$, \eqref{eq:kernel} and \eqref{eq:singlelimit}
specialize to
\begin{align}
 H_N(Y) P_N(Y)&=A_1 H_0(Y)+\sum_{j=1}^N H_j(Y)S_j(Y),\label{eq:finite}\\
 F(X)&=A_1 H_0(Y)+\sum_{j\ge1} H_j(Y)S_j(Y).\label{eq:series}
\end{align}

\subsubsection{The derivative test}
For an analytic function $G$ on $\cW$ define the following
numbers using only $G'$ and the critical data. For $0\le a<p^N$ set
\begin{equation}\label{eq:test}
 R_N(a;G)=\frac{1}{p^N}\sum_{\zeta^{p^N}=1}
         \zeta^{-a}\zeta G'(\zeta-1)
       -\left(a-\frac{p^N}{2}\right)[Y^a]P_N(Y).
\end{equation}
The two terms use the same representatives for the exponents.
The shift by $p^N/2$ comes from differentiating the finite
interpolation kernel.

For $\kappa=2$, Theorem A specializes to this test:
$\mathcal R_N(a;G)=R_N(a;G)$. Conditions (3)--(4) characterize
$F_{\min}$ among interpolants of growth at most one, and the
last maximum is at most $Bp^{-N}$ for $p^N>h$.

\begin{proposition}[Error at finite level]\label{prop:uniform}
If $G=F+\Log Q$, then for every $N\ge0$ and $0\le a<p^N$,
\[
 R_N(a;G)=q_N(a)+
   \sum_{j>N}\ \sum_{\substack{0\le t<p^j\\t\equiv a\bmod p^N}}
                         t\,b_j(t).
\]
In particular $|R_N(a;G)-q_N(a)|_p\le Bp^{-N}$ uniformly in $a$.
\end{proposition}
\begin{proof}
With $i=a=0$ in the weight notation of \eqref{eq:atroot}
the sum over the other weights is empty. The error is
therefore precisely \eqref{eq:centraltail}, which gives
the stated identity and bound.
\end{proof}

The proof gives an explicit reconstruction. For $0\le a<h$,
\[
   [Y^a]Q_{\min}(Y-1)=\lim_{N\to\infty}R_N(a;\Fmin),
\]
with error at most $Bp^{-N}$ as soon as $p^N>h$. In particular
the interval in Theorem A refers to exponents of $Y$, and the
test uses no values of the local height at nontrivial characters.

\section{Analytic variation of the character vectors}
\label{sec:families}

\subsection{Which moments are prescribed?}
In \S\ref{sec:polynomials} the vector at every critical node
is $v^{\rm alg}_{\chi,i}$. The construction uses only those exponents $0\le i\le d$ for which the
test lies on the chosen component. We now fix one such $i,\chi$ and vary the test
according to
\begin{equation}\label{eq:vartest}
 \theta_s(x)=\chi^{-1}(x)x^i\wt^s,\qquad
  X_{\theta_s}=\gamma^{i-a}\chi^{-1}(\gamma)\exp(ps)-1 .
\end{equation}
Here $s$ denotes displacement from the chosen weight.
For $i=a$ and $\chi=1$ the arithmetic argument of
\eqref{eq:hw-min} is $c+s$.
The values of an analytic family at $s=(p-1)p^\nu$ for all
large $\nu$ determine its germ. The corresponding exponents
$i+(p-1)p^\nu$ exceed $d$ for large $\nu$. Prescribing these
moments adds information to the data of
\eqref{eq:symbolvalue}.

We describe how this information is supplied in
\cite[\S\S5--9]{Fan}. The hypotheses on a refinement or a
local model below apply only to that comparison. The
polynomials of Proposition~\ref{prop:finite} are defined
independently of these choices.

\subsection{The compact cell for a refinement}
Consider first an untwisted refinement $g$ of $f$ as in
\cite[(6.1)--(6.2)]{Fan}. Write
\[
       U_pg=\alpha_g g,\qquad h_g=v_p(\alpha_g)<d+1,
         \qquad g-\alpha_g V_pg=f^{[p]} .
\]
At good level $g=f-\beta V_pf$ for the other root $\beta$.
At ramified level with $a_p(f)\ne0$ we take $g=f$.
For refinements after a finite-order twist the compact
cell is taken for the twisted form with its transported
periods \cite[\S9.1]{Fan}.

Let $J_g$ be the compact-section map of \cite[\S6.1]{Fan}.
Extend unit tests by zero, set $\ell_u(x)=\log_p x$ on the
units, and put
\[
        v_{g,\chi,i}(s)=J_g(\theta_s),\qquad
                  \mu_g^\sigma=-M^\sigma\circ J_g .
\]
With $\ell_u(x)=\log_p x$ on the units, the character family
satisfies $d\theta_s/ds=\ell_u\theta_s$, so its $m$-th coefficient
is $\theta_0\ell_u^m/m!$. These locally analytic tests and their
integer moments determine the germ by \cite[Proposition~6.1]{Fan}.

There is a conductor factor even in the comparison at $s=0$.
For $n>0$ the cell formula \cite[(6.6), (6.10)]{Fan} gives
\[
 J_g(\chi^{-1}x^i)=\chi(-1)\alpha_g^{-n}v^{\rm alg}_{\chi,i},
 \qquad
 \mu_g^\sigma(\chi^{-1}x^i)
       =-\chi(-1)\alpha_g^{-n}A_{i+1,\chi}.
\]
The sign is from the translating entry $-b$; the $V_p$ term
is periodic modulo $p^{n-1}$ and contributes zero for a
primitive character, including $n=1$.

At the trivial character set $P_{f,p}(T)=(1-\alpha_g T)B_g(T)$
and write $\Lambda_f^\sigma(1,i+1)$ for the full normalized
value in \eqref{eq:hw-nodes} with $L$ in place of $L^{(p)}$
and $\chi=1$. In the matching sign, \cite[(6.12)]{Fan} gives
\[
 \mu_g^\sigma(x^i)=
     -(1-p^i/\alpha_g)B_g(p^{-i-1})\Lambda_f^\sigma(1,i+1).
\]
Here the depleted value instead has the factor
$P_{f,p}(p^{-i-1})$. Both formulas vanish in the opposite sign
space. In particular the trivial-character formula cannot be
obtained by simply putting $n=0$ in the ramified formula.

\subsection{Refined uniqueness}
In contrast with the depleted problem, the positive-conductor
values in the preceding refined interpolation determine the
distribution for slope $h_g<d+1=\kappa-1$, by
\cite[Proposition~11.2]{Fan}. Indeed, using the degree-$d$
polynomial $(x-u)^d$ on a residue ball $u+p^N\Zp$ and finite
character inversion gives an error $O(p^{1+N(h_g-d-1)})$ in
recovering the unramified moments. The strict inequality makes
this error tend to zero. At the boundary $h_g=d+1$ that argument
no longer gives uniqueness. In the depleted problem the ambiguity
is exactly \eqref{eq:bounded}.

\subsection{Two regulator identities for a refinement}
To see what the period measures, let
\[
        \mathcal A_\mu(T)=
           \int_{\Zp^\times}(1+T)^x\,d\mu_g^\sigma(x)
\]
be the Amice transform. We use the projector $T_{\chi,n}$
and the operator $\mathcal U_s$ of \eqref{eq:T}--\eqref{eq:RJ}
below, here acting on scalars. For $n>0$,
\begin{equation}\label{eq:amice}
 -M^\sigma(v_{g,\chi,i}(s))
           =T_{\chi,n}\big(\mathcal U_s\partial^i\mathcal A_\mu\big).
\end{equation}
Indeed $\partial=(1+T)d/dT$ inserts $x$, $\mathcal U_s$
inserts $\wt^s$, and the Gauss projection inserts
$\chi^{-1}$. This is \cite[(9.1)]{Fan}. It retains the
period of the modular symbol throughout.

For the arithmetic regulator one starts with an Iwasawa
class $z$ for $\check W$ in the notation of \cite[\S9]{Fan}.
Let $q$ be its $\psi=1$ vector, $e_{\alpha_g}$ the crystalline
eigenvector normalized there, and $\mathcal L_{e_{\alpha_g}}$
Kato's scalar regulator. In the common range of localization
at sufficiently large $n$, \cite[Theorem~9.1]{Fan} reads
\[
 \mathcal L_{e_{\alpha_g}}(\operatorname{Tw}_1 z)
              (\chi^{-1}x^{i+1}\wt^s)
 =\alpha_g^{-n}
    \left\langle T_{\chi,n}
       \big(\mathcal U_s\partial^i(1-\varphi)q\big),e_{\alpha_g}
    \right\rangle .
\]
For the inverse Tate twist of the local zeta element this
uses the period of \cite[Theorem~16.6]{Kato}. The Tate twist
accounts for the exponent $i+1$ on the left. Comparing to
\eqref{eq:amice} requires keeping track of the period and the
input class as well as the power of $\alpha_g$.

\subsection{Geometric periods in the supercuspidal case}
For a supercuspidal $\pi_p$ the model of \cite[\S\S4--5]{Fan}
realizes the strong dual $\mathcal E=(\Pi^{\rm an})'_b$
of the locally analytic representation in a coefficient
space on a finite cover $\Sigma$ of the Drinfeld half-plane.
Write $\iota_d:\mathcal E\hookrightarrow\mathcal F_d$ for
the Hodge inclusion. Let $P_{\chi,i}$ be an equivariant lift
of \eqref{eq:algvector} to the dual of $\mathcal F_d$, using
one fixed lift of the bottom de Rham coefficient for all
vectors. For multiplication by a function $b$ write $M_b$.
The polynomial convention of \S\ref{sec:curves} gives
\[
 P_{\chi,i}\circ\iota_d=v^{\rm alg}_{\chi,i},\qquad
 P_{\chi,i}=(-1)^iP_{\chi,0}\circ M_{z^i}
                       \qquad\text{\cite[(5.3)]{Fan}} .
\]
We seek a family of vectors $v_{\chi,i}(s)$ satisfying
\begin{equation}\label{eq:moments}
 \begin{aligned}
 A_u v_{\chi,i}(s)&=\chi(u)u^{-i}\langle u\rangle^{-s}v_{\chi,i}(s),\\
 v_{\chi,i}(r)(e)&=P_{\chi,i}(z^r\iota_d e)
        &&(e\in\mathcal E,\ r\in(p-1)\Z_{\ge0})
 \end{aligned}
\end{equation}
for the indicated integers in the disk. In particular $r=0$
recovers the algebraic vector. Uniqueness of the germ follows
after evaluation on each $e$ by using $r=(p-1)p^\nu$.
The second equation is essential. Multiplication of a solution
by a nonconstant analytic scalar with value one at zero would
preserve the unit character and initial vector.

The geometric multiplier is defined on
\[
 \Sigma^\times=\{x\in\Sigma:|z(x)^{p-1}-1|_p<1\},\qquad
                 \ell_\Sigma=\frac{\log(z^{p-1})}{p-1}.
\]
On this open set $d\ell_\Sigma=dz/z$ and
$\ell_\Sigma(uz)=\ell_\Sigma(z)+\log_p u$.
If $P_{\chi,i}$ extends continuously to sections on
$\Sigma^\times$, let $P_U$ be the bounded period on a
controlling affinoid $U$ as in \cite[Proposition~5.1]{Fan}.
The solution is
\begin{equation}\label{eq:transport}
 Q_s(f_0)=P_U\!\left(\exp(s\ell_\Sigma)f_0|_U\right),\qquad
                 v_{\chi,i}(s)=Q_s\circ\iota_d .
\end{equation}
By \cite[Proposition~5.1]{Fan}, this is analytic for
$|s|_p\|\ell_\Sigma\|_U<p^{-1/(p-1)}$.
After shrinking the disk, $\exp(r\ell_\Sigma)=z^r$
uniformly on $U$ for $r$ divisible by a sufficiently high
power of $p$ and by $p-1$, giving \eqref{eq:moments}.
Thus the multiplier is applied before restriction to
the Hodge subspace.

\subsection{Conductors and domains of the geometric family}
The extension criterion for the fixed period is
\cite[Theorem~5.3]{Fan}. For sufficiently large $n$ the translates
of a fixed controlling affinoid satisfy
$|z-b|_p\le p^{-n}\|z\|_{U_0}\le p^{-1}$. Hence
$\|\ell_\Sigma\|\le p^{-1}$ and \eqref{eq:transport} is analytic
for $|s|_p\le1$, as in \cite[Theorem~5.2]{Fan}.
Conversely \cite[Corollary~5.4]{Fan} excludes the unscaled
moments of the equivariantly lifted bottom period at the trivial
character. The global scalar value \eqref{eq:hw-centre} is
nevertheless defined.

For precision, the geometric radii in \cite[Theorems~10.1--10.3]{Fan}
are given in the coordinate
$W'=(1+X)/(\gamma^{i-a}\chi^{-1}(\gamma))-1$. For an integer
$A\ge2$ put $u=\lfloor A/2\rfloor$, $\delta=A/2-u$ and
\[
       R_n(A)=p^{-(1/(p-1)+\delta)p^{u+1-n}} .
\]
Let $\pi_{\min}$ be a twist of $\pi_p$ of minimal conductor
exponent. For the geometric period specified there and
$n\ge\lceil a(\pi_p)/2\rceil+2$, the radius for a single
vector germ is $R_n(a(\pi_{\min}))$. The radius compatible
with all the prescribed vector germs at fixed $i$ on the
component is $R_n(a(\pi_p))$. Here $a(\pi)$ denotes the
Artin conductor exponent. A continuous linear functional
can increase the radius of a power series. An obstruction
after taking the scalar period therefore needs a separate
argument, given in \S\ref{sec:separation} for elliptic curves.

\subsection{Comparison with the de Rham regulator in all degrees}
For this comparison use the local representation $W$ of
\cite[\S7.3]{Fan}, with $\Pi=\Pi(W)$, and write
$D=D_{\rig}(\check W)$ for the module of its Cartier dual.
These symbols refer to Fan's local model before the central
twist of \S\ref{sec:construct}. The chosen lift determines
$d_0\in\DdR(W)$ above the Hodge quotient and hence a
covector $\beta_{d_0}$ on $\DdR(D)$ by Cartier duality.
Write
\[
                 q^\sigma=\operatorname{Res}_{\Zp}M^\sigma
                               \in D^{\psi=1}.
\]
For the scalar period we use the same normalization in
$q^\sigma$ as in \eqref{eq:symbolvalue}. We describe the
map from \eqref{eq:moments} to the regulator, with the
operators of \eqref{eq:T} and \eqref{eq:RJ} on this $D$.

By \cite[Proposition~8.1 and Theorem~8.2]{Fan}, the map from
the coefficient space into $\Nrd(D)$ carries multiplication by
$z$ to $\partial$, and the two factors $(-1)^{\kappa-1}$ in
restriction and period cancel. The algebraic sign $(-1)^i$
is retained. For nonnegative $r\in(p-1)\Z$ and sufficiently
large $n$ this gives
\begin{equation}\label{eq:integerreg}
 M^\sigma(v_{\chi,i}(r))
     =(-1)^i\beta_{d_0}T_{\chi,n}(\partial^{i+r}q^\sigma).
\end{equation}
For $b=i+r$ the last projection is
$p^{nb}b!\operatorname{pr}_{\chi,n}([t^b]\iota_n q^\sigma)$
by Taylor differentiation. The factor from $\varphi q^\sigma$
comes from level $n-1$ and has zero primitive projection at
level $n$. On $(1-\varphi)q^\sigma$, $\mathcal U_r=\partial^r$
for these $r$. Both families are analytic on $|s|_p\le1$ for
large $n$. The identity theorem at $r=(p-1)p^\nu$ gives
\begin{equation}\label{eq:genreg}
 \begin{aligned}
 M^\sigma(v_{\chi,i}(s))
   &=(-1)^i\beta_{d_0}T_{\chi,n}
                  \big(\partial^i\mathcal U_s(1-\varphi)q^\sigma\big)\\
   &=(-1)^i\beta_{d_0}\mathcal J_{\chi\omega^{-i},q^\sigma}(i+s).
 \end{aligned}
\end{equation}
The shift of the finite label uses $x^i=\omega^i\langle x\rangle^i$
and the inverse character in the Gauss projector.
These Kirillov moments can also be prescribed directly, by
\cite[Theorem~7.2]{Fan} for an absolutely irreducible local
representation, including trianguline cases.
In the supercuspidal comparison, specialization at $s=0$ gives
\[
 M^\sigma(v_{\chi,i}(0))=A_{i+1,\chi}
          =F(X_{i+1,\chi})=F_{\min}(X_{i+1,\chi}).
\]
Equality of these critical values does not imply equality of the
analytic germs.

\section{Comparison with Fan and Rodrigues Jacinto}\label{sec:compare}

Throughout this section and \S\ref{sec:fouriercomparison},
$E$ is the supercuspidal elliptic curve of \S\ref{sec:elliptic}.
We take $i=0$ and the plus sign.

There are two separate comparisons. We first compare the local
families, keeping both the period and the lift of the de Rham
vector fixed. In \S\ref{sec:fouriercomparison} we return to
the global function of \cite[(11.6)]{Fan} and compute its Taylor
coefficients at the trivial character.

We compare functions on the disks
\[
             X_\chi(w)=\chi^{-1}(\gamma)\exp(pw)-1,
                   \qquad |w|_p\le1.
\]
Here $w=0$ is a finite character, and on the central disk
$w=s-1$. Write $\mathcal P_\chi(w)$ for the period of Fan's
weight-two character vector with the fixed lift of its de Rham
coefficient and the period of \eqref{eq:critical}.
Write $\mathcal J_{\chi,q}(w)$ for the vector-valued chart of
Rodrigues Jacinto with local input $q$, as in \eqref{eq:RJ}.
The convention is to keep the finite label in the Gauss sum
fixed. The Mellin test is $\chi^{-1}\wt^w$.

\begin{mainB}[Comparison at a single conductor]
For every sufficiently large $n$ and all primitive $\chi$ of
conductor $p^n$ trivial on $\Delta$, one has
\[
 \mathcal P_\chi(w)=\beta\mathcal J_{\chi,q^+}(w),\qquad
 \mathcal P_\chi(0)=\Fmin(X_\chi(0))=F(X_\chi(0)).
\]
Here $q^+$ is the class of the plus modular symbol, and $\beta$
is the covector attached to the chosen lift. For each such $n$,
at least one of these $\chi$ satisfies
\[
                  \Fmin(X_\chi(w))\ne\mathcal P_\chi(w)
                         \quad\text{as germs at }0 .
\]
More generally, fix any input $q$ of the de Rham regulator for
this representation and any fixed scalar projection. At every
sufficiently large $n$, no nonzero rigid analytic function on
$\cW$ realizes the projected germs for all the above $\chi$
of that conductor.
\end{mainB}

The first equality is the weight-two specialization of
\cite[Theorems~7.2 and~8.2]{Fan}. For the obstruction we adapt
the localization argument of \cite[Proposition~10.5]{Fan}.
That proposition considers the primitive moments at all large
conductors together. We fix one conductor and divide the
localized vector by the Amice transform of the proposed
function. The connection in rank two then forces a contradiction.

\subsection{The de Rham chart}
Let $K/\Qp$ contain the fixed coefficient data. We extend it at
any one level to include the character values. Use Hodge--Tate
weights for which the cyclotomic character has weight $1$.
Put $D=D_{\rig}(V\otimes K)$ over the Robba ring $\cR_K$,
and $\cN=\Nrd(D)$. These are the weight-two conventions of
\cite[\S7]{Fan} and \cite[\S II.3.2]{RJ}. Indeed the
cohomological representation of $f$ is $H^1_{\rm et}$ of
the curve after the modular identification. Its dual agrees
with its twist by one under the polarization, and $f$ has
trivial nebentype. Thus $D$ has weights $0,1$.

Denote the Robba variable by $T_{\!R}$, and put
$t_R=\log(1+T_{\!R})$, $\partial=t_R^{-1}\nabla$ on $\cN$.
It acts by $(1+T_{\!R})d/dT_{\!R}$ on scalars. We use
\cite[Lemma~I.2 and Proposition~I.3]{RJ}. In particular
$D\subset\cN\subset t_R^{-1}D$. For $q\in D^{\psi=1}$
let $y=(1-\varphi)q\in\cN^{\psi=0}$. At sufficiently large
$n$ write $K_n=K\otimes_{\Qp}\Qp(\mu_{p^n})$ and use the
Taylor localization
\[
 \iota_n=\varphi^{-n},\qquad
 T_{\!R}\longmapsto\zeta_{p^n}\exp(t/p^n)-1,\qquad
 \iota_n\partial=p^n\frac{d}{dt}\iota_n .
\]
On the appropriate annular stage it takes $\cN$ to
$K_n[[t]]\otimes_K\DdR(D)$. In particular it retains higher
Taylor coefficients even when only the constant term is
critical.

Let $U_n=(\Z/p^n\Z)^\times$ and let $\sigma_a$ act on the
cyclotomic factor of $K_n$. For a primitive $\chi$ of conductor
$p^n$ set
\begin{equation}\label{eq:T}
 \pr_{\chi,n}(c)=\frac{1}{\gSum(\chi)}
               \sum_{a\in U_n}\chi(a)\sigma_a(c),\qquad
 T_{\chi,n}(d)=\pr_{\chi,n}([t^0]\iota_n d).
\end{equation}
Here $\gSum(\chi)$ uses the cyclotomic factor. The ratio is
invariant on that factor. In particular
$\pr_{\chi,n}(\zeta_{p^n}^i)=\chi^{-1}(i)$ for $p\nmid i$.

The chart of the big logarithm in
\cite[\S I.3.4, formula~(3)]{RJ} is
\begin{equation}\label{eq:RJ}
 \mathcal J_{\chi,q}(w)
       =T_{\chi,n}\big(\mathcal U_w(1-\varphi)q\big),\qquad
            \mathcal U_w=(\wt^w)(\partial).
\end{equation}
The operator is the analytic interpolation of multiplication
by characters on unit classes \cite[Proposition~I.13]{RJ}.
The localization restricts the domain. By
\cite[Lemma~I.17 and Remark~I.18]{RJ}, the sufficient condition
for a varying character $\vartheta$ near $1$ is
$v_p(\vartheta(\gamma)-1)>p^{N(D)-n}$ for a fixed $N(D)$.
Thus $\vartheta=\wt^w$ is allowed for all $|w|_p\le1$ once
$n$ is large, uniformly in the label. The de Rham values are
related to the Bloch--Kato exponentials by
\cite[Theorem~I.27]{RJ}. We use the chart formula itself.
In particular we do not extrapolate a value at the trivial
character from an open set around ramified characters.

\subsection{Scalar evaluation and the period}
In Fan's geometric construction fix the equivariant lift of
the bottom period. Let $v_{\chi,0}(w)$ be the resulting
character vector with prescribed moments as in
\cite[(5.1), Theorem~5.2]{Fan}. The unit action on this vector
is $\chi\wt^{-w}$. The lift gives a de Rham vector $d_0$
above the Hodge quotient, hence a covector $\beta=\beta_{d_0}$
on $\DdR(D)$ by Cartier duality. We keep this covector fixed.
Write $M^+$ for the period functional and $q^+$ for its
restriction to $\Zp$ in the representation-theoretic model
of \cite[\S\S7--8]{Fan}. Use the period of \eqref{eq:critical}
on both sides, scaling $M^+$ and $q^+$ by the same constant.
In particular $q^+\in D^{\psi=1}$.

By \cite[Theorem~7.2, Proposition~8.1, Theorem~8.2 and (8.4)]{Fan},
on each sufficiently ramified disk of the trivial tame branch,
\begin{equation}\label{eq:match}
  \mathcal P_\chi(w):=M^+(v_{\chi,0}(w))
       =\beta\mathcal J_{\chi,q^+}(w),\qquad
  \mathcal P_\chi(0)=A_{\chi^{-1}(\gamma)} .
\end{equation}
Indeed the local representation is absolutely irreducible.
A line after scalar extension would be de Rham and would give
a Weil line by potentially semistable comparison, contradicting
supercuspidality. The weight-two index in Fan's formulas is
$j=0$, with plus parity, sign $(-1)^j=1$ and trivial shift
in (8.5). At $w=0$ the value follows from
\cite[Proposition~2.4]{Fan} and \S\ref{sec:neron}. It is the
value of $\Fmin$ since $\Log$ vanishes at the node.

A finite label in \eqref{eq:T} is an index of a Gauss projector.
Rodrigues Jacinto writes the argument of (3) as $\chi\vartheta$.
In the modular-symbol convention the test on the units is
$\chi^{-1}\vartheta$, as one sees from
$\pr_{\chi,n}(\zeta_{p^n}^i)$. Throughout the comparison
$X_\chi(w)$ uses this latter test. In particular the inverse
on the finite label does not change $w$ to $-w$.

\subsection{The Kato input}
There are two uses of Kato's class in the comparison. In
\eqref{eq:v} we divide by Euler factors in a completed local
module. For a de Rham chart one starts with an actual
$\psi=1$ vector. In \cite[\S II.3.2]{RJ} it is the image of
a localized Kato class under the Iwasawa comparison.
A formal power series in the completion $R$ need not converge
at any torsion point other than the origin.

Here is the precise signed comparison. Use first both periods
of \cite[\S2]{Zhou}, with the same tame newvector and Betti
normalization. Write $q_{\rm Z}^\pm$ for the two signed inputs
in that normalization. Writing the conductor as $p^a M$ with $p\nmid M$, the
newvector of $f$ is fixed at level
$\Gamma_0(p^a)\cap\Gamma_1(M)$ by triviality of the nebentype. By the local
irreducibility just checked, \cite[Theorem~0.1]{Zhou} gives
\[
       q_{\rm Kato,Z}=q_{\rm Z}^+-q_{\rm Z}^-
\]
after the local Iwasawa comparison. Here we use the identification
of the signed maps in \cite[\S2.1, after Proposition~2.2]{Fan}.
For our even labels the minus term pairs to zero throughout
the chart. Indeed $\operatorname{diag}(-1,1)$ fixes the
divisor $\{0\}-\{\infty\}$. In the diagonal action described
just before \cite[Lemma~2.3]{Zhou} its tame component lies
in the chosen tame subgroup and its negative determinant
contributes complex conjugation. Hence $M^-$ changes sign
under its local action, whereas the character vector has
eigenvalue $\chi(-1)=1$. Formula (7.4) of \cite{Fan}, applied
to this functional, gives $\beta\mathcal J_{\chi,q_{\rm Z}^-}=0$.
Consequently the same scalar charts are obtained from
$q_{\rm Kato,Z}$ after the plus period conversion. This uses
the signed combination with compatible choices. The obstruction
below applies to the regulator with arbitrary input, independently
of any identification of two normalizations of Kato's class.

At the trivial character \cite[Corollary~5.4]{Fan} excludes
an analytic vector germ with the specified unscaled moments
of the equivariantly lifted bottom period. That assertion
concerns a vector with a prescribed moment sequence. We compare scalar functions only on ramified disks.

\subsection{Separation at one conductor}\label{sec:separation}

We prove the last assertion of Theorem B. In this subsection $D$
may be any rank-two de Rham \'etale module of Hodge--Tate
weights $0,k$, $k>0$, with absolutely irreducible Weil
representation. The elliptic curve has $k=1$ in this notation.
Fix $q\in D^{\psi=1}$ and $\beta\in\DdR(D)^\vee$ over a
finite extension $K$ of $\Qp$. All bounds on the conductor
below are independent of the nonnegative integer moment.

\subsubsection{All moments at one level}
The projector $e_\Delta=|\Delta|^{-1}\sum_{\delta\in\Delta}
\sigma_\delta$ on the module retains all the charts under
consideration. In fact $\mathcal U_w$ commutes with the
$\Delta$-action, and
$T_{\chi,n}\sigma_\delta=\chi(\delta)^{-1}T_{\chi,n}$.
We may therefore replace $q$ by $e_\Delta q$ and set
$y=(1-\varphi)e_\Delta q$.

For each primitive character $\theta$ modulo $p^n$ and
$b\ge0$ with $\theta|_\Delta=\omega^b|_\Delta$ put
$\chi=\theta\omega^{-b}$. This has the same conductor for
$n\ge2$ and is trivial on $\Delta$. We have
\begin{equation}\label{eq:moment}
 \begin{aligned}
 X_\chi(b)&=(\theta^{-1}x^b)(\gamma)-1,\\
 \beta\mathcal J_{\chi,q}(b)
   &=\beta T_{\theta,n}(\partial^b y)\\
   &=p^{nb}b!\,\pr_{\theta,n}\big([t^b]\beta(\iota_n y)\big).
 \end{aligned}
\end{equation}
Here $x$ is the identity character. For the character shift, the
multiplier at $w=b$ on the units is
$\omega^{-b}(x)x^b$. To check the finite character shift, decompose
$y$ into blocks $(1+T_{\!R})^i\varphi(y_i)$ for
$1\le i<p$ by $\psi y=0$. The operator $\partial$ preserves
the blocks, and $\omega^{-b}(\partial)$ multiplies the $i$th
one by $\omega(i)^{-b}$. After taking the constant term at
level $n$, that block belongs to $\zeta_{p^n}^i K_{n-1}$
tensored with the de Rham space. Every cyclotomic exponent
in this expression is congruent to $i$ modulo $p$. By
\eqref{eq:T} the factor $\omega(i)^{-b}$ changes the projector
for $\chi$ to that for $\theta$. This is the shift in
\cite[proof of Theorem~8.2 and discussion after Proposition~10.5]{Fan}.
The last equality in \eqref{eq:moment} is Taylor differentiation.
The blocks can be fixed before $b$ is chosen, since differentiation
of analytic sections preserves the common annular domain.

\begin{lemma}\label{lem:local}
Let $G$ be a rigid analytic function on $\cW$. Suppose that
at a fixed sufficiently large $n$ the following equalities
hold as germs for every primitive $\chi$ of conductor $p^n$
trivial on $\Delta$.
\begin{equation}\label{eq:germs}
              G(X_\chi(w))=\beta\mathcal J_{\chi,q}(w).
\end{equation}
Extend $G$ by zero to the other tame components. Let $\mu$
be its inverse Mellin transform and put
\[
       g(T_{\!R})=\int_{\Zp^\times}(1+T_{\!R})^x\,d\mu(x).
\]
Then $\iota_n g=\beta(\iota_n y)$ as power series in $t$.
\end{lemma}
\begin{proof}
We use the Amice and Mellin isomorphisms in
\cite[pp.~6--7 and \S0.5.3]{RJ}. In particular $g$ is analytic
on the open unit disk, and $\psi g=0$ since $\mu$ is supported
on the units. It is invariant under $\Delta$ since $G$ is
supported on the trivial component. Both sides of
\eqref{eq:germs} are analytic on $|w|_p\le1$. The identity
theorem gives their equality at every integer $b\ge0$.

Write $c_b=[t^b](\iota_n g-\beta(\iota_n y))$.
Localizing the Amice transform gives
\[
 p^{nb}b!\,\pr_{\theta,n}([t^b]\iota_n g)
     =\int_{\Zp^\times}\theta^{-1}(x)x^b\,d\mu(x).
\]
Indeed the integrand before projection is
$\zeta_{p^n}^x\exp(xt/p^n)$, expanded at $t=0$.
The equality follows coefficientwise by continuity of the
distribution. By \eqref{eq:moment} the primitive projections
of $c_b$ therefore vanish for $\theta|_\Delta=\omega^b|_\Delta$.
The other primitive projections vanish since both coefficients
transform by $\delta^{-b}$ on the cyclotomic factor, by
$\Delta$-invariance and $t\mapsto\delta t$.

Finally $c_b$ has trace zero from $K_n$ to $K_{n-1}$.
In the above unit decomposition each Taylor coefficient belongs
to a sum of the spaces $\zeta_{p^n}^i K_{n-1}$ with $p\nmid i$,
which have trace zero for $n\ge2$. The same argument applies to
$g$, or one can sum $\zeta_{p^n}^x$ over the last Galois fibre
inside the integral. Thus every imprimitive character sum
vanishes as well. Fourier inversion on $U_n$, applied to
$a\mapsto\sigma_a c_b$ after adjoining the character values,
gives $c_b=0$ for every $b$.
\end{proof}

\subsubsection{A nonzero scalar transform}
The following argument isolates where a single conductor
suffices. Use the connection $\partial$ on $\cN$ and the
induced connection on the dual.

\begin{lemma}[Horizontal sections]\label{lem:horizontal}
Neither $\cN$ nor its dual has a nonzero horizontal section
over the fraction field of $\cR_K$.
\end{lemma}
\begin{proof}
A horizontal meromorphic section is analytic. On an annulus
of definition choose an analytic basis. At an interior pole
of maximal order $d>0$ among its coordinates, differentiation by
$(1+T_{\!R})d/dT_{\!R}$ has a pole of order $d+1$ in at least
one coordinate. The analytic connection matrix contributes
poles of order at most $d$. Working over finite extensions at
the poles rules them all out. On every closed subannulus
the quotient thus extends analytically, giving a Robba section.

Such a horizontal section localizes to a constant in $t$ at
a sufficiently high level. The open subgroup fixing the
cyclotomic coefficients fixes this expansion, hence the section
by injectivity of Taylor localization. Here the annular stage
may be chosen stable under the unit action as in
\cite[Lemma~I.2 and Proposition~I.3]{RJ}. The resulting finite
orbit spans a representation of a finite abelian quotient.
After finite scalar extension there is a nonzero eigenvector
with a finite character. Twisting by its inverse gives a
cyclotomic invariant in the corresponding twist of
$D[1/t_R]$ or $D^\vee[1/t_R]$, since
$\cN[1/t_R]=D[1/t_R]$. This is a crystalline period by
\cite[\S I.2.2]{RJ}. But a finite scalar twist and duality
preserve absolute irreducibility of the Weil representation.
Its inertia invariants vanish, since otherwise the entire
plane would be unramified and would have a Frobenius eigenline.
In particular there can be no crystalline period.
\end{proof}

\begin{proposition}[The obstruction at one conductor]\label{prop:one}
For every sufficiently large $n$, \eqref{eq:germs} on the
complete primitive layer of conductor $p^n$ implies $G=0$.
\end{proposition}
\begin{proof}
Suppose $G\ne0$. Its Amice transform $g$ in
Lemma~\ref{lem:local} is nonzero. In the fraction field of
the Robba ring form the vector
\[
                         u=y/g.
\]
Taylor localization is injective on the common annular ring
and extends to meromorphic germs. Concretely one can choose a
field factor of $K_n$ and expand at its primitive root. A nonzero
analytic function on the annulus has a nonzero Laurent germ
there. Inverting the Taylor series of $g$ is therefore legitimate
even when its constant term vanishes. By Lemma~\ref{lem:local},
\[
          \beta(\iota_n u)=1,\qquad
          \beta(\iota_n\partial u)=
          \beta(\iota_n\partial^2 u)=0.
\]
If $\partial u=0$ we contradict Lemma~\ref{lem:horizontal}.
Otherwise $u,\partial u$ are independent, by applying the
displayed functional to a putative dependence. In this basis
the coefficient of $u$ in $\partial^2u$ is zero by the same
display and injectivity. The dual vector taking values $1,0$
on $u,\partial u$ is therefore horizontal. This again
contradicts Lemma~\ref{lem:horizontal}.
\end{proof}

\begin{proof}[Proof of Theorem B]
Equation~\eqref{eq:match} gives the equalities. Apply
Proposition~\ref{prop:one} first to an arbitrary fixed
projection, and then to the matched period and $G=\Fmin$.
The latter is nonzero by \eqref{eq:critical} and nonvanishing
of twists. The projection can be any fixed de Rham covector,
including one chosen using a Hodge section. The conclusion
uses the full collection of primitive labels at the specified
conductor.
\end{proof}

\begin{remark}[A single label over $\Qp$]
If $G,D,q,\beta$ are defined over $\Qp$, the equalities
\eqref{eq:germs} are Galois equivariant in $\chi$. Indeed the
coefficient action sends $\chi$ to its conjugate in both
numerator and denominator of \eqref{eq:T}. The cyclotomic
tensor factor is kept separate. The primitive labels trivial
on $\Delta$ form a single orbit, as their values on $\gamma$
are all the primitive $p^{n-1}$st roots of unity. In this case
a nonzero $G$ cannot match even one of the germs at that level.
Theorem B needs no rationality of the lift over $\Qp$.
\end{remark}

\subsubsection{The order of the finite label}
For completeness one can also test a global function using
the forward finite label. This tests a different identification
of the arguments. We state only a simultaneous assertion for
this convention.

\begin{proposition}[The forward character convention]\label{prop:forward}
For fixed $q,\beta$ there is no nonzero analytic $G$ on $\cW$
such that
\[
      G(\chi(\gamma)\exp(pw)-1)=\beta\mathcal J_{\chi,q}(w)
\]
as germs for all sufficiently large conductors and every
primitive label trivial on $\Delta$ at those conductors.
\end{proposition}
\begin{proof}
Fix a nontrivial finite character $\nu$ of $\Gamma$, of
conductor $p^a$, and extend it trivially over $\Delta$.
Take $n$ sufficiently large relative to $a$.
In the variable $\vartheta(\gamma)-1$ the disk of convergence
for the fixed projector in \eqref{eq:RJ} contains both
$\vartheta=1$ and all $\vartheta=\nu\wt^w$ for $|w|_p\le1$, by
\cite[Lemma~I.17]{RJ}. The asserted equality at the label
$\chi$ extends on that disk by analytic uniqueness, with
$\exp(pw)$ replaced by $\vartheta(\gamma)$ and $\mathcal U_w$
by $\vartheta(\partial)$.

For nonnegative $b$ divisible by $p-1$, the unit block
calculation of \eqref{eq:moment}, now at depth $a$, gives
\[
 T_{\chi,n}\big((\nu x^b)(\partial)y\big)
                 =T_{\chi\nu^{-1},n}(\partial^b y).
\]
Indeed a block indexed by $i\bmod p^a$ has localization
in $\zeta_{p^n}^i K_{n-a}[[t]]\otimes_K\DdR(D)$ and the
additional multiplier is $\nu(i)$. Here $n-a$ may be taken
beyond the localization bound for these finitely many blocks.
Compare the asserted equality at $\chi$ with
$\vartheta=\nu x^b$ and at $\chi\nu^{-1}$ with $\vartheta=x^b$.
Writing $z=\nu(\gamma)$, we obtain
\[
 G(z\chi(\gamma)\gamma^b-1)
              =G(z^{-1}\chi(\gamma)\gamma^b-1).
\]
Letting $b=(p-1)p^i$ tend to zero $p$-adically proves
$G(zY-1)=G(z^{-1}Y-1)$ on the whole disk by the identity
theorem. This holds for every such $\nu$. As squaring
permutes the $p$-power roots of unity, $G(Y-1)$ is invariant
under multiplication of $Y$ by each such root. The assumed
identities now give \eqref{eq:germs} on a full sufficiently
deep layer, contradicting Proposition~\ref{prop:one}.
\end{proof}

\subsection{Finite prescribed derivatives}\label{sec:patch}

\begin{mainC}[Finite Taylor conditions]
Fix finitely many distinct sufficiently ramified labels on
$\cW$ and nonnegative integers $d_\chi$. There is a unique
polynomial $Q$ of degree $<h+\sum_\chi d_\chi$ such that
$G=F+\Log Q$ satisfies
\[
 G\equiv C\bmod X^{h+1},\qquad
 G(X_\chi(w))\equiv\mathcal P_\chi(w)\bmod w^{d_\chi+1}
                           \quad\text{for every chosen }\chi .
\]
For a full set of labels of one sufficiently large conductor,
take all $d_\chi=d$. The coefficient norms of these polynomials
tend to infinity as $d\to\infty$.
\end{mainC}

For a sufficiently ramified label put $x_\chi=\chi^{-1}(\gamma)-1$ and
\[
 D_\chi(w)=\frac{\mathcal P_\chi(w)-F(X_\chi(w))}{pw}.
\]
By \eqref{eq:match} the singularity is removable.
Since $\Log(X_\chi(w))=pw$, this quotient gives the exact
local correction. In particular
\[
 D_\chi(0)=\frac{\mathcal P_\chi'(0)}p
                -(1+x_\chi)F'(x_\chi).
\]
The first derivative agrees with the minimal interpolation
precisely when $D_\chi(0)=Q_{\min}(x_\chi)$. All derivatives
agree precisely when $D_\chi(w)=Q_{\min}(X_\chi(w))$ as germs.

\begin{proof}[Proof of Theorem C]
Since $Q\equiv Q_{\min}\bmod X^h$ is equivalent to the central
condition, write $Q=Q_{\min}+X^h W$. At each chosen label we
need
\begin{equation}\label{eq:patch}
 W(X_\chi(w))\equiv
   \frac{D_\chi(w)-Q_{\min}(X_\chi(w))}{X_\chi(w)^h}
                                      \pmod{w^{d_\chi}}.
\end{equation}
The denominator is a unit of the local power series ring
because $x_\chi\ne0$. The derivative $X_\chi'(0)=p(1+x_\chi)$
is nonzero. Thus \eqref{eq:patch} prescribes exactly one class
modulo $(X-x_\chi)^{d_\chi}$. The nodes are distinct since
all labels are trivial on $\Delta$. The Chinese remainder
theorem gives a unique polynomial $W$ of degree
$<\sum_\chi d_\chi$ over a common finite coefficient field.
An exponent zero imposes no condition, and if all exponents
are zero we take $W=0$. This proves existence and uniqueness.
Only the constant terms of the local germs entered the
compatibility test. The argument works for arbitrary Taylor
data with those constant terms.

Fix now a complete primitive layer in the range of Theorem B.
Its finitely many germs have coefficients in a single finite
extension $K'$ of $K$, fixed as the Taylor order increases,
by \eqref{eq:RJ}. Let $Q_d$ be the polynomial for common order
$d$. Suppose some subsequence with $d\to\infty$ had bounded
coefficient norm $\sup_i|[X^i]Q_d|_p$. Compactness of closed
bounded balls in $K'$ and diagonal extraction give a further
subsequence converging coefficientwise to $Q\in\cA_{K'}$.
The uniform coefficient bound gives convergence on every
strict closed subdisk, hence of every fixed Taylor coefficient
at each of the finitely many nodes.

It follows that $F+\Log Q$ has all the prescribed germs on
this layer. It is nonzero, since it still interpolates all
of \eqref{eq:critical}. This contradicts Theorem B and proves
that the norms tend to infinity.
\end{proof}

The same compactness argument applies to any uniformly bounded
sequence of corrections in $\cA_{K'}$ whose prescribed Taylor orders
tend to infinity at every label of this layer. The obstruction persists even
if one drops both the degree bound and the polar condition.
In particular, the distinction between $L_p^{\min}$ and the
projected de Rham families is independent of the order of
vanishing at the centre.

\section{Central coefficients and a counterexample}\label{sec:fouriercomparison}

\subsection{The critical interpolation of Fan}

Fan's critical interpolation $F$ also defines a global function
\[
                  L_p^{\rm Fan}(E,s)=F\big(\exp(p(s-1))-1\big).
\]
This notation always refers to \cite[(11.6)]{Fan}.
By Theorem A, $F$ satisfies the finite-value, growth and Fourier
conditions; it is the selected interpolation if and only if
$F\equiv C\pmod{X^{h+1}}$. The BSD leading ideal alone is a
weaker condition, as Proposition~\ref{prop:bsd-test} makes precise.
The next proposition expresses its central coefficients as sums
over complete layers of characters. Put
\[
 \mathscr C_{n,j}=\sum_{\ord(\zeta)=p^n}
      \frac{\zeta A_\zeta}{(\zeta-1)^j},\qquad
 \mathscr C_j=\sum_{n\ge 1}\mathscr C_{n,j}\quad(j\ge1).
\]

\begin{proposition}[The central Laurent expansion]\label{prop:bsd-twists}
The sums converge and
\begin{equation}\label{eq:bsd-laurent}
 \frac{F(X)}{\Log(X)}=\frac{A_1}{X}-\sum_{j\ge1}\mathscr C_jX^{j-1}
\end{equation}
as a Laurent expansion at zero. For $j\le\varphi(p^{N+1})$
and the bound $B$ of \eqref{eq:layers},
\[
 \left|\mathscr C_j-\sum_{n=1}^N\mathscr C_{n,j}\right|_p
       \le Bp^{-N}.
\]
\end{proposition}
\begin{proof}
At each finite stage partial fractions give
\[
 \frac{p^N P_N(Y)}{Y^{p^N}-1}
     =\sum_{\zeta^{p^N}=1}\frac{\zeta A_\zeta}{Y-\zeta}.
\]
The residues agree and both sides vanish at infinity. Set
$Y=1+X$ and multiply by $X$. After cancellation the normalized
denominator on the left has constant term one and tends
coefficientwise to $\log(1+X)/X$. By \eqref{eq:series} and the convergence of $P_N$ this
proves convergence of the layer sums and \eqref{eq:bsd-laurent}.

For the bound use $b_n(a)$ from \eqref{eq:layers}.
They are uniformly bounded and have zero sums over the fibres
of reduction modulo $p^{n-1}$ by \cite[(11.2)--(11.4)]{Fan}.
In the group ring of the cyclic group of order $p^n$ with
generator $T$ let $b_n=\sum_a b_n(a)T^a$. Thus
$\Phi_{p^n}(T)b_n=0$, where $\Phi_{p^n}$ is the cyclotomic
polynomial. On this kernel over $\mathbf Q_p$, $T-1$ is
invertible. For $e_n=\varphi(p^n)$ we have
\[
 \Phi_{p^n}(1+Z)=Z^{e_n}+pR_n(Z),\qquad
 R_n\in\mathbf Z_p[Z],\quad R_n(0)=1 .
\]
Since $R_n(T-1)$ is a unit in the integral group ring,
$(T-1)^{-e_n}$ acts on this kernel by $-p^{-1}R_n(T-1)^{-1}$.
Multiplying by $(T-1)^{e_n\lceil j/e_n\rceil-j}$ after
$\lceil j/e_n\rceil$ such inversions bounds the coefficients
of $(T-1)^{-j}b_n$ by $Bp^{\lceil j/e_n\rceil}$. The transform
of $b_n$ equals $A_\zeta$ at exact order $p^n$ and vanishes at
smaller orders. By orthogonality $\mathscr C_{n,j}$ is $p^n$
times the coefficient of $T^{-1}$ in $(T-1)^{-j}b_n$.
Hence $|\mathscr C_{n,j}|_p\le Bp^{\lceil j/e_n\rceil-n}$,
giving the bound by the ultrametric inequality.
\end{proof}

\subsection{An arithmetic application}\label{sec:arith}
We now apply the construction to the leading coefficient.
This is the only comparison that uses the main conjecture.
Write $r=\operatorname{rank}E(\Q)$ and $B_r=[X^r]\Fmin$.
For the polar section, \cite[Theorems~C and~D and the proof
of Theorem~D]{FW} give
\[
     h=r,\qquad B_r\ne0,\qquad
     [(s-1)^r]L_p^{\min}(E,s)=p^r B_r .
\]
In particular $p^r B_r$ generates the Birch--Swinnerton-Dyer
leading ideal. We work over $\Qp$ in this comparison.

The two cases of \eqref{eq:hw-jet-data} have an arithmetic
interpretation. Suppose $r>0$, let $B$ be the matrix of the
polar height in a basis of $E(\Q)\otimes\Qp$, and let
$\mathbf l$ be the column of local logarithms in this basis.
Then $B$ is invertible and $\mathbf l\ne0$.
By \cite[\S1.5]{Height} and the local variation formula above,
the height matrices for all sections are
$B+t\mathbf l\mathbf l^{\rm t}$, after a nonzero rescaling of $t$.
Their determinants are
\[
 \det B\big(1+t\mathbf l^{\rm t}B^{-1}\mathbf l\big).
\]
The degree-$r$ coefficient in \cite[Theorem~C]{FW} is zero
exactly when this determinant is zero. Since $h=r$ and $h$
is independent of the section, the first case $m=r$ in
\eqref{eq:hw-jet-data} is equivalent to
$\mathbf l^{\rm t}B^{-1}\mathbf l=0$: the interpolant and
its nonzero degree-$r$ coefficient are then independent of
the section. In the second case $m=r-1$ the degree-$r$
coefficient varies nontrivially and vanishes for a unique
section, precisely as the determinant does. Equivalently
the first case occurs when the polar height restricted to
the kernel of the local logarithm is degenerate. In particular
$r=1$ always gives the second case. These implications use
the arithmetic results of \cite{FW}, not just interpolation.

\begin{proposition}[The leading term of the Fourier interpolation]\label{prop:bsd-test}
In rank zero $\Fmin=F$, and all interpolants of
\eqref{eq:bounded} have the same nonzero central value.
For $r>0$, $A_1=0$ and the integer
$\nu=\min\{j\ge1:\mathscr C_j\ne0\}$ exists. Then
\[
 \ord_{s=1} L_p^{\rm Fan}(E,s)=\nu,\qquad
 [(s-1)^\nu] L_p^{\rm Fan}(E,s)=-p^\nu\mathscr C_\nu .
\]
The order and leading coefficient predicted by the $p$-adic
Birch--Swinnerton-Dyer formula up to a unit hold for
$L_p^{\rm Fan}$ precisely when
\begin{equation}\label{eq:fan-criterion}
 \mathscr C_j=0\ (1\le j<r),\qquad
              -\mathscr C_r/B_r\in\Zp^\times .
\end{equation}
More generally, when $r>0$ a function $F+\Log Q$ in
\eqref{eq:bounded} has the predicted order and leading
coefficient up to a unit after the same substitution precisely when
\[
 Q=Q_{\min}+(u-1)B_r X^{r-1}+X^rW,\qquad
            u\in\Zp^\times,\quad W\in\cA_{\Qp}.
\]
\end{proposition}
\begin{proof}
The value $A_1$ is fixed by interpolation. For $r=0$ we have
$h=0$, while for $r>0$ the value vanishes by the order formula
for $\Fmin$. In the latter case $F$ is nonzero by nonvanishing
of twists, so \eqref{eq:bsd-laurent} gives a first nonzero
$\mathscr C_\nu$. Use $\Log(X)=X+O(X^2)$ and
$X=\exp(p(s-1))-1=p(s-1)+O((s-1)^2)$ to obtain the stated
order and coefficient. Comparing with $p^r B_r$ proves
\eqref{eq:fan-criterion}. Since $C(X)=B_r X^r$ in this case,
\eqref{eq:min} gives
\[
 Q_{\min}=\sum_{j=1}^{r-1}\mathscr C_j X^{j-1}
                       +(\mathscr C_r+B_r)X^{r-1}.
\]
Finally the difference from $\Fmin$ is $\Log(X)(Q(X)-Q_{\min}(X))$. Its coefficients
below degree $r$ vanish exactly when $Q-Q_{\min}$ is divisible
by $X^{r-1}$. The new coefficient in degree $r$ is then
$B_r+[X^{r-1}](Q-Q_{\min})$. This proves the last assertion.
\end{proof}

\subsection{The curve of conductor 1325}\label{sec:fan-example}

\begin{mainD}[A simple zero in rank at least two]
Let $E_0$ be the curve $y^2+y=x^3+x^2-8x-6$ and take $p=5$.
It has conductor $1325$, is supercuspidal at $5$ and has absolutely
irreducible $E_0[5]$ over $G_{\Q}$. One has
\[
 \ord_{s=1}L_5^{\rm Fan}(E_0,s)=1
                   <2\le\operatorname{rank}E_0(\Q).
\]
\end{mainD}

The proof of Theorem D is independent of the main conjecture and the height pairing. We check the local representation and the
rank bound, then compute the derivative from the first two
nontrivial layers of the plus modular symbol and bound the tail.

\subsubsection{The curve and its local representation}
The given model has
\[
 c_4=400,\qquad c_6=2600,\qquad \Delta=5^4\cdot53.
\]
It is minimal, with multiplicative reduction at $53$. At $5$
the short form, with coordinates $x+1/3$ and $y+1/2$, has
coefficients $-25/3$ and $-325/108$. Take $u^3=5$ and put
$x+1/3=u^2 x'$, $y+1/2=u^3 y'$. The equation becomes
\[
                y'^2=x'^3-(u^2/3)x'-13/108 .
\]
This has good reduction. Over the maximal unramified extension
the tame generator $u\mapsto\zeta_3 u$ acts on the special
fibre by a nontrivial cubic scaling of $x'$ fixing $y'$.
Thus on a prime-to-$5$ rational Tate module the inertia
eigenvalues are the two primitive cube roots. Indeed the
action has order three and determinant one. Frobenius exchanges
the two lines since $5\equiv-1\bmod 3$. The Weil representation
is absolutely irreducible, with conductor exponent two by
tameness and absence of invariants. This gives supercuspidal
type and conductor $N=25\cdot53$.

Counting points gives $a_2=a_3=-2$. At $3$ the characteristic
polynomial on $E_0[5]$ has discriminant $(-2)^2-4\cdot3=-8$,
a nonsquare modulo $5$. There is no invariant line over
$\mathbf F_5$. Any invariant line over its algebraic closure
would be an eigenline of complex conjugation, whose two
eigenlines are defined over $\mathbf F_5$. This proves absolute
irreducibility.

Take $P=(-3,0)$ and $Q=(-2,2)$. The polynomial
$4x^3+4x^2-32x-23$ has no root modulo $7$, so $E_0(\mathbf Q)$
has no point of order two. At the good prime $13$ direct
counting and the addition law give
\[
 \#E_0(\mathbf F_{13})=20,\qquad
 5\bar P=(2,6),\qquad 5\bar Q=(6,6).
\]
These are distinct nonzero points of order two. They generate
the full $2$-primary subgroup, so multiplication by $5$ after
reduction kills $2E_0(\mathbf Q)$. The images prove independence
of $P,Q$ modulo $2E_0(\mathbf Q)$, hence the required rank bound.

\subsubsection{A finite calculation with the plus symbol}
Let $f$ be the newform of $E_0$. Write $\Phi(t)$ for the
weight-two plus symbol on $\{t\}-\{\infty\}$, in the normalization
of \eqref{eq:critical}. Thus $\Phi(-t)=\Phi(t)$ and
$\Phi(\infty)=0$. Since $U_5 f=0$, the depleted form in
\cite[(2.5)--(2.7)]{Fan} is $f$ itself. For
$g=\left(\begin{smallmatrix} a&b\\ c&d\end{smallmatrix}\right)
\in\mathrm{SL}_2(\mathbf Z)$ put
\[
                  m(c,d)=\Phi(b/d)-\Phi(a/c).
\]
This depends only on $[c:d]\in\mathbf P^1(\mathbf Z/N)$ by
$\Gamma_0(N)$-invariance. All such pairs occur by reduction
of $\mathrm{SL}_2(\mathbf Z)$. The symbol is nonzero by
the nonvanishing of twists in \S\ref{sec:construct} and the finite Fourier evaluations in
\cite[(2.12), Proposition~2.4]{Fan}. Unimodular paths generate
by continued fractions.

Reversal, evenness and the triangle relation give
\begin{align*}
 m(c,d)+m(d,-c)&=0,\qquad m(c,d)+m(d,c)=0,\\
 m(c,d)+m(d,-c-d)+m(-c-d,c)&=0.
\end{align*}
For the triangle use right multiplication by
$\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$
and its square. Since $a_2=-2$ we also have
\begin{equation}\label{eq:fan-t2}
 -2m(c,d)=m(c,2d)+m(2c,d)+m(2c,c+d)+m(c+d,2d).
\end{equation}
Indeed the paths for $T_2$ are the images under $z\mapsto 2z$,
$z\mapsto z/2$ and $z\mapsto(z+1)/2$, by integrating the
weight-two Hecke identity. The three matrices have distinct
kernel lines modulo $2$. One kills the first column of $g$
modulo $2$ and another kills the second. Dividing the even
column by two gives the first two symbols, up to common
scaling of the bottom row by a unit modulo $N$. For the third
matrix both image columns are nonzero modulo two, with even sum.
Insert their half-sum between them. Each resulting determinant
is one, giving the last two terms.

Index the $30\cdot54=1620$ projective pairs by the ordered lists
\[
 (1,j)\ (0\le j<h),\qquad (j,1)\ (0\le j<h,\ \ell\mid j)
 \qquad \big((\ell,h)=(5,25),(53,53)\big),
\]
in lexicographic order of the two list indices, starting at zero.
For the four relations above the matrix of $6480$ rows has rank
$1619$ modulo $1009$, with the last column free. Setting the last
entry to $2$ and taking centred lifts of the solution gives an
integer vector $w$ satisfying every row over $\mathbf Z$. Its
largest absolute entry is $5$ and $\sum_i w_i^2=4416$. We include
the exact calculation below. The modular rank gives a lower bound
for the rank in characteristic zero. The nonzero integer vector
gives the opposite bound. Consequently $m(c,d)=\lambda w_{I(c,d)}$
for a single nonzero scalar $\lambda$, where $I$ is the index just
defined. No assertion on the valuation of $\lambda$ is needed.

Let $M(t)=\Phi(t)/\lambda$. A continued fraction for $t$ with
successive denominators $0,1,\ldots$ gives $M(t)$ by adding
$w_{I(u,v)}$ for consecutive denominators $u,v$. To see this,
join consecutive convergents, starting at $\infty$. When the
determinant is $-1$, negate the first column. Evenness gives
$w_{I(-u,v)}=w_{I(u,v)}$. This also proves integrality of $M(t)$
for every rational $t$.

\subsubsection{The derivative in the Fourier rule}
The calculation gives $M(0)=0$, so $A_1=0$. In this
calculation only we divide the coefficients and polynomials in
\eqref{eq:layers} by $\lambda$. Thus for $n\ge1$ put
\[
 b_n(j)=\sum_{u\in\mu_4} M\left(\frac{-[u\gamma^j]_{n+1}}{5^{n+1}}\right),
 \qquad S_n(Y)=\sum_{j=0}^{5^n-1}b_n(j)Y^j ,
\]
where brackets denote a representative modulo $5^{n+1}$
and $\gamma=\exp(5)$. Periodicity makes the choice immaterial.
In the notation of \cite[(11.1)--(11.6)]{Fan} the critical
degree is zero and the tame character is trivial. Hence
\[
 \lambda^{-1}F(Y-1)
     =\sum_{n\ge1}H_n(Y) S_n(Y),\qquad
 H_n(Y)=\frac{5^n\log Y}{Y^{5^n}-1}.
\]
In particular $H_n(1)=1$. The zero fibre sums of
\cite[(11.4)]{Fan} give $S_n(1)=0$ and, grouping indices
$j=a+k5^{n-1}$,
\[
 S_n'(1)=5^{n-1}\sum_{a=0}^{5^{n-1}-1}
             \sum_{k=0}^4 k\,b_n(a+k5^{n-1})\in5^{n-1}\mathbf Z .
\]
Uniform convergence on strict closed subdisks permits extraction
of the linear coefficient. Thus $\lambda^{-1}F'(0)=\sum_n S_n'(1)$,
with all terms from $n=3$ on in $25\mathbf Z_5$.

Modulo $25$ and $125$ respectively, $\gamma$ is $6$ and $81$,
and the lists of fourth roots of unity are $(1,7,18,24)$ and
$(1,57,68,124)$. In increasing order of $j$ we obtain
\[
\begin{aligned}
 b_1&=(-2,2,6,0,-6),\\
 b_2&=(4,-4,0,8,-4,\ -2,2,4,-8,0,\ 4,-4,4,6,8,\\
    &\hspace{2em}2,8,0,0,0,\ -8,-2,-8,-6,-4).
\end{aligned}
\]
It follows that
\[
 \lambda^{-1} F'(0)\equiv -10-250\equiv 15\pmod{25\mathbf Z_5}.
\]
In particular $F'(0)\ne0$. Since $X'(1)=5$, Fan's function
has a simple zero at $s=1$. This proves Theorem D.

In particular $\mathscr C_1=-F'(0)\ne0$ by \eqref{eq:bsd-laurent}.
The first vanishing in \eqref{eq:fan-criterion} fails. Applying
the arithmetic comparison of \S\ref{sec:arith} gives
$Q_{\min}(0)=\mathscr C_1$. Thus the correction cancels this
linear term without changing any of the finite character values.

\appendix
\section{Exact verification of the symbol calculation}
The following Python code uses only integer arithmetic. In the
Chinese remainder lift, $901$ and $425$ are the idempotents for
$25$ and $53$, respectively. Each list in \texttt{rows} denotes
the sum of the indicated coordinates with repetitions. The
pivots certify the rank bound. The subsequent check over the
integers certifies the lift before the two layers are evaluated.

\begingroup\footnotesize
\begin{verbatim}
def loc(c,d,p,m):
    if c%p: return d*pow(c,-1,m)%m
    return m+(c*pow(d,-1,m)%m)//p

def I(c,d):
    return 54*loc(c,d,5,25)+loc(c,d,53,53)

def reps(p,m):
    return [(1,j) for j in range(m)]+[(j,1) for j in range(0,m,p)]

def rows():
    for a,b in reps(5,25):
        for u,v in reps(53,53):
            c,d = 901*a+425*u,901*b+425*v
            i = I(c,d)
            yield [i,I(d,-c)]
            yield [i,I(d,c)]  # evenness and reversal
            yield [i,I(d,-c-d),I(-c-d,c)]
            yield [i,i,I(c,2*d),I(2*c,d),I(2*c,c+d),I(c+d,2*d)]

q = 1009
P = {}
for row in sorted(rows(),key=len):
    t = {j:row.count(j) for j in row}
    while t:
        j = min(t)
        a = t[j]
        if j not in P:
            P[j] = {k:b*pow(a,-1,q)%q for k,b in t.items()}
            break
        for k,b in P[j].items():
            t[k] = (t.get(k,0)-a*b)%q
            if not t[k]: del t[k]
assert set(P)==set(range(1619))
w = [0]*1619+[2]
for j in reversed(range(1619)):
    s = -sum(b*w[k] for k,b in P[j].items())
    w[j] = (s+504)%q-504
assert all(sum(w[j] for j in row)==0 for row in rows())
assert max(map(abs,w))==5 and sum(x*x for x in w)==4416

def M(a,b):
    u,v,s = 1,0,0
    while b:
        h,a,b = a//b,b,a%b
        u,v = v,u+h*v
        s += w[I(u,v)]
    return s

assert M(0,1)==0
for m,g,U in [(25,6,[1,7,18,24]),(125,81,[1,57,68,124])]:
    B = [sum(M(-u*g**j,m) for u in U) for j in range(m//5)]
    print(B,sum(j*x for j,x in enumerate(B)))
\end{verbatim}
\endgroup

\end{document}